\documentclass[a4paper,11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}
\newtheorem{mainthm}{Main Theorem}

\title{Finiteness and Exact Chromatic Profiles of Automatic Graphs}
\author{Cha Zhengxuan\\Independent researcher\\{\small\href{mailto:2929081680@qq.com}{2929081680@qq.com}}}
\date{Preprint, version 4.3 --- 19 December 2026}
\newcommand{\BCL}{\mathsf{BCL}}
\newcommand{\RC}{\mathsf{RegCol}}
\newcommand{\FC}{\mathsf{FinCol}}
\newcommand{\RS}{\mathsf{RecSep}}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\N}{\mathbb N}

\newcommand{\blank}{\square}
\newcommand{\om}{\omega_{\mathrm{fin}}}
\newcommand{\crg}{\chi_{\mathrm{reg}}}
\begin{document}
\maketitle

\begin{abstract}
We determine the arithmetical complexity of three finiteness problems for word-automatic graphs, posed in work of Barcel\'o, Figueira and Morvan (MFCS 2023) and Morvan's 2025 thesis. Bounded clique size and finite regular colorability are $\Sigma^0_1$-complete, whereas ordinary finite colorability is $\Sigma^0_2$-complete. We obtain a strict inclusion chain, strengthening the separation between ordinary finite colorability and bounded clique size already established by Morvan through a uniform hardness construction with prescribed odd girth. Recognizable separability on synchronous relations is also $\Sigma^0_1$-complete.
Our reductions encode computation length, finite-state collisions and c.e. range cardinality into graph invariants. We establish chromatic amplification without decreasing odd girth for the classical odd-coordinate NEPS product. Beyond computability, for each prescribed odd-girth bound $g\ge5$, a single binary length-preserving automatic relation realizes every pair of extended integers $2\le K\le L\le\infty$ as ordinary and regular chromatic numbers through effective regular restrictions, with clique number two. The difference between abstract finite witnesses and finite-state realizations thus extends from decision complexity to an exact structural spectrum. We also establish a decidability boundary between commutative and group-valued finite observations.
\end{abstract}

\noindent\textbf{2012 ACM Subject Classification:} Theory of computation $\to$ Regular languages; Theory of computation $\to$ Computability.

\section{Introduction}
Automatic structures describe infinite objects by finite automata and admit decidable first-order model checking \cite{BG}. Does this effectiveness extend to finite witnesses whose size is not fixed? For word-automatic graphs, three natural witnesses are a bound on finite cliques, an ordinary finite coloring, and a finite coloring recognizable by automata. The implications between them are immediate; their computability properties are not.

Write $\om(G)$ for the supremum of finite clique sizes, $\chi(G)$ for the ordinary chromatic number, and $\crg(G)$ for the chromatic number when each color class must be regular. Use $\infty$ if no finite bound exists. Then
\[
 \om(G)\le\chi(G)\le\crg(G).
\]
Let $\BCL,\FC,\RC$ denote finiteness of these three invariants, respectively, and $\RS$ recognizable separability of two relations by a finite union of regular rectangles. Bounded clique size is stronger than absence of an infinite clique. Regular colorability and separation of edges from equality express the same finite-state conflict test.

\paragraph*{Classification.}
Barcel\'o, Figueira and Morvan \cite[Section~7]{BFM} ask whether these finiteness problems are decidable and whether the implications reverse. Morvan \cite[Section~VIII.6]{MorvanThesis} explicitly conjectures $\Sigma^0_1$-completeness of finite regular colorability (VIII.6.1), $\Sigma^0_2$-completeness of ordinary finite colorability (VIII.6.8), and decidability of bounded clique size (VIII.6.9). Our classification addresses these three complexity questions. Read literally, the pairwise-disjointness wording of Conjecture~7.2 in \cite{BFM} is incompatible with the inclusions stated immediately after it. The discussion there asks whether either reverse implication holds; our result addresses that question by proving strictness of both inclusions, not the literal assertion of pairwise disjointness. The second strict inclusion had already been established in \cite[Section~VIII.6]{MorvanThesis}.
\begin{center}
\begin{tabular}{@{}lp{.28\linewidth}p{.47\linewidth}@{}}
\toprule
Problem & Original claim (paraphrase) & Classification or contribution \\
\midrule
7.1 / VIII.6.1 & $\RC,\RS$ undecidable & Both $\Sigma^0_1$-complete \\
VIII.6.8 & $\FC$ complexity & $\Sigma^0_2$-complete \\
7.2 & Neither implication reverses & $\RC\subsetneq\FC\subsetneq\BCL$; second strict inclusion known \cite{MorvanThesis}, strengthened here \\
7.3 / VIII.6.9 & $\BCL$ decidable & Refuted: $\Sigma^0_1$-complete \\
\bottomrule
\end{tabular}
\end{center}
For synchronous inputs, a proposed clique bound can be checked by a finite tuple test, and a proposed regular coloring by a finite-state conflict test. An ordinary coloring instead requires one bound valid on every finite induced subgraph. This difference explains the upper bounds; the following theorem supplies matching hardness.

\begin{mainthm}[Computability classification]\label{thm:summary}
The following bounds hold under computable many-one reductions.
\begin{enumerate}
\item On synchronous word-automatic inputs (arity $r\ge2$ for $\RS$), $\BCL,\RC,\RS$ are $\Sigma^0_1$-complete, the complement of $\BCL$ is $\Pi^0_1$-complete, and $\FC$ is $\Sigma^0_2$-complete. The graph classes satisfy
$\RC\subsetneq\FC\subsetneq\BCL$.
\item The same classifications for $\RC,\FC,\RS$ hold on rational inputs, for $\RS$ at each fixed arity $r\ge2$. A rational relation is accepted by a finite multitape machine with independently idle tracks. Graph inputs are promised valid, with regular domains (see Section~\ref{sec:input}).
\end{enumerate}
The hardness and strictness witnesses of part 1 can be binary and length-preserving, with symmetric irreflexive graphs. For $\RC$ and diagonal $\RS$ one may supply a program promised to compute an ordinary two-coloring, with regular two-colorings in positive cases. For $\FC$ one may prescribe clique number two and any finite lower bound on odd girth.
\end{mainthm}

\paragraph*{From decision problems to exact invariants.}
The reductions encode three different aspects of computation. Nested blocks turn run length into clique size (Section~\ref{sec:cliques}); shifted rows force finite-state collisions while retaining a computable two-coloring (Section~\ref{sec:shifted}); odd-cycle switches and chromatic amplification turn enumerated range size into ordinary color demand (Section~\ref{sec:fincol}). The last construction gives the exact formula
\[
 \chi(G_{e,r})=\max(2,|W_e|),
\]
where $W_e$ is the c.e. range of program $e$, and infinite range gives infinite chromatic number. It keeps clique number two and odd girth at least $2r+1$.

This permits a sharper question than strict inclusion: how large can the difference between ordinary and regular chromatic numbers be? The answer is that every admissible pair occurs, even in regular restrictions of one fixed relation.
\begin{mainthm}[Joint profiles in a fixed relation]\label{cor:jointprofiles}
For each integer $g\ge5$, there exists a fixed binary length-preserving automatic relation $B$ that realizes every pair of extended integers $2\le K\le L\le\infty$ by an effectively given regular union of whole components $V_{K,L}$, with
\[
 \om(B[V_{K,L}])=2,\quad \chi(B[V_{K,L}])=K,\quad
 \crg(B[V_{K,L}])=L,\quad \operatorname{og}(B[V_{K,L}])\ge g.
\]
For fixed finite $K$, the domains can be chosen increasing in $L$, with their union at finite $L$ equal to $V_{K,\infty}$.
\end{mainthm}
Section~\ref{sec:profiles} preserves the enumerated range while excluding every finite regular coloring, then uses a marked product to cap the regular chromatic number at $L$. The ordinary color demand is therefore set by the event count, and the regular demand by the marker width. This proves Main Theorem~\ref{cor:jointprofiles} using the event-count construction of Main Theorem~\ref{thm:summary}.

\paragraph*{Changing the observation class.}
A regular witness distinguishes conflicting words by a finite monoid observation. What happens if that monoid is required to have a particular algebraic structure? Section~\ref{sec:obsalgebra} gives Main Theorem~\ref{thm:algebra}: commutative finite observations admit a decision procedure even with prescribed invertible letters, whereas finite group observations do not, already on regularly two-colorable automatic graphs. This extends the same observation viewpoint; it is not a prerequisite for the classification or the joint profiles.

\paragraph*{Relation to earlier work.}
The binary automatic coloring/separation correspondence and fixed-color hardness are established in \cite{BFM,Koecher}; Cuvelier and Morvan classify homomorphisms to fixed finite targets \cite{CM}. Here the target size is existentially quantified: fixed-target hardness alone does not settle this question. Automatic CSPs study automaton-presented constraints and instances \cite{BulatovAutomaticCSP}. Barcel\'o, Figueira and Morvan report the undecidability of unrestricted recognizable separation for rational (asynchronous) relations in their introduction \cite[Section~1]{BFM}. Their fixed-bound undecidability theorems for synchronous inputs are distinct from that background statement. We do not claim priority for asynchronous undecidability; we emphasize the unrestricted synchronous classification, its completeness level, and the restricted witnesses. Ordinary finite colorability is classically $\Sigma^0_2$-complete for recursive graphs \cite{BeigelGasarch}; our encoding has finite length layers, clique number two and prescribed odd girth. Infinite-clique existence is decidable \cite{KL,BGLZ}, unlike uniform finite-clique boundedness.

Morvan's thesis \cite[Section~VIII.6]{MorvanThesis} establishes an automatic graph with no triangles and infinite chromatic number by taking the disjoint union of iterated Mycielski graphs, with edges preserving word length. Thus neither that existence statement nor its finite-component version is claimed as new here. Our event-count construction supplies a distinct uniform reduction, exact chromatic numbers, and any prescribed finite lower bound on odd girth. A public GitHub research record labeled 12 October 2026 \cite{OpenProblemsCatalog} studies the same three complexity conjectures (Q3075--Q3077), records the respective upper bounds and an automatic shift-graph example, and explicitly leaves the three general decision questions unresolved. These upper bounds and the qualitative counterexamples are not novelty claims of this paper. The principal contributions of this manuscript are the matching hardness reductions and the exact joint-profile theorem. The graph-product arguments and algebraic-observation results are included with their proofs and cited antecedents, without asserting priority for the auxiliary product theorem or the general algebraic boundary. The classical graph-product and finite-observation tools are credited at their points of use. These contribution descriptions are statements of the results established in the manuscript, not a claim that an exhaustive priority search has been completed.

\paragraph*{Reading the paper.}
Section~\ref{sec:prelim} supplies the finite witness tests. Sections~\ref{sec:cliques}--\ref{sec:profiles} form the core proof of the classification and exact profiles. Section~\ref{sec:obsalgebra} treats the algebraic extension; Section~\ref{sec:communication} records consequences. The appendices give general palette transfer, quantitative observation resources and further refinements.

\section{Preliminaries}\label{sec:prelim}
Let $\Sigma$ be a finite alphabet and let $\#$ be a fresh padding symbol. The convolution of a tuple of words is formed by padding the shorter words on the right to the maximum length and reading the resulting columns. A relation is \emph{automatic} if its convolutions form a regular language. Automatic relations are effectively closed under Boolean operations (relative to legal convolutions), projection and coordinate permutation. A graph $G=(V,E)$ is word-automatic if $V\subseteq\Sigma^*$ is regular and $E\subseteq V^2$ is automatic. Our constructions are undirected simple graphs; their edge languages reject padding, except where explicitly noted. The lower bounds thus apply also to the more general input convention of \cite{BFM}.

\paragraph*{Input conventions and promises.}\label{sec:input}
Fix effective encodings of finite alphabets, finite automata and finite multitape machines; a graph input includes a domain DFA and an edge description. Synchronous descriptions use legal padded convolutions. A rational input permits independently idle tracks, with each transition reading at most one letter on each track. The arity of separation is fixed and both input relations have that arity over the same alphabet. Valid graph descriptions specify a symmetric irreflexive relation on the declared regular domain. For synchronous graphs these validity tests are effective; for rational graphs we assume validity and do not claim a general validity test. A supplied coloring program is an additional promise of totality and correctness on the domain. Completeness on a promised class means that the upper-bound predicate agrees with the intended property on valid inputs and the computable lower-bound map lands in that class on every source input. No classification of promise violations is asserted. Regular rectangles are products of unary regular languages, restricted to the domain when applicable.

We work with the extended finite-budget invariants in $\N\cup\{\infty\}$. In particular, $\chi(G)=\infty$ means that no finite ordinary proper coloring exists, and $\crg(G)=\infty$ means that no finite regular proper coloring exists; no distinction between infinite cardinalities is intended. Both chromatic invariants are zero on the empty vertex set. Use $\om(\varnothing)=0$. Uniform boundedness of finite cliques is stronger than absence of an infinite clique. Length-preserving edges confine each component to a finite length layer. A regular coloring is equivalently a DFA with state outputs, by taking the product of its class automata or reading off output fibers. Separators may use any finite number of rectangles.

\paragraph*{Program numbering and effectiveness.}
Fix an acceptable numbering $(\varphi_e)_{e\in\N}$ of the unary partial computable functions, with a universal evaluator and the parameter ($s$-$m$-$n$) theorem. Throughout the event-count and avoidance constructions, $W_e=\operatorname{range}(\varphi_e)$; a range enumeration can be simulated by dovetailing computations on all inputs. The parameterized recursion theorem for this numbering is used in Section~\ref{sec:profiles} (see \cite{RogersComputability}). Finite automata and explicit program transformations described as effective are obtained uniformly from the finite input descriptions and parameters. By contrast, an equivalence asserting existence of a coloring does not, by itself, assert a total algorithm for finding an optimal coloring or deciding whether one exists.

\paragraph*{The common quotient criterion.}
Formally, an observer is a morphism $h:\Sigma^*\to M$ to a finite monoid. Write $h^r$ for coordinatewise application on $r$ words. For a nonempty class $\mathcal H$ of observers closed under finite products, allow each side of a rectangle to be a union of fibers of an observer in the class. A finite coloring uses the same convention for color classes relative to the vertex domain. Allowing all finite monoids recovers the regular languages via transition monoids. Here recognizable separation means separation by a finite union of regular rectangles. Write $\Id_V$ for equality restricted to the vertex domain $V$. Completeness is under computable many-one reductions on the stated input descriptions and promises.

\emph{Criterion.}
Let $A,B$ be relations of equal positive arity $r$. An $\mathcal H$-separator (a finite union of such rectangles) containing $A$ and avoiding $B$ exists exactly when
\[
  h^r(A)\cap h^r(B)=\varnothing\qquad\text{for some }h\in\mathcal H.
\]
For $(A,B)=(E,\Id_V)$ this is finite $\mathcal H$-colorability.

Taking the product of all side observers makes a separator constant on $h^r$-fibers. In the empty-union case choose any observer, since the class is nonempty. Conversely take the inverse image of $h^r(A)$, a finite union of rectangles. For edges versus equality this means exactly that $h$ distinguishes every adjacent pair. For a fixed $h$, rational images are computable finite sets: track one monoid value per tape, retaining it on idle moves, and test reachability. This proves the common criterion and gives semidecision for effectively enumerable observer classes. The classification in Main Theorem~\ref{thm:summary} is proved by the reductions below.

\begin{lemma}[Effective finite tests]\label{lem:upper}
For synchronous word-automatic inputs, existence of a $k$-clique is decidable for each fixed $k\geq1$. The problems $\BCL$, $\RC$ and $\RS$ belong to $\Sigma^0_1$.
\end{lemma}
\begin{proof}
Test nonemptiness on $k$ tracks subject to membership, pairwise inequality and adjacency. Accept boundedness at the first missing size. For $\RC,\RS$ enumerate observers as in the common quotient criterion above.\end{proof}

\begin{lemma}[Binary coding]\label{lem:binary}
An automatic graph over a finite alphabet admits an effective binary presentation preserving its edges and all three finiteness properties, as well as any ordinary computable coloring with at least one color.
\end{lemma}
\begin{proof}
Use injective fixed-length blocks, decoding whole padding blocks as single pads and rejecting invalid words. This gives an isomorphism preserving regular classes in both directions by homomorphic image and inverse image. Decode to transfer programs. Adding all noncodes as isolates preserves finiteness and, for nonempty graphs, the three numerical invariants.\end{proof}

\subsection{Finite verification and the order of quantifiers}\label{sec:obsquotient}
For a finite map $f$ on $V$, the quotient $G/f$ has vertices $f(V)$ and edges $(f\times f)(E)$, retaining loops. For a complete deterministic word automaton $D$, let $H_D$ be the quotient by its reached-state map $h_D(x)=\delta_D(q_0,x)$ (not a test of acceptance). Its optimal output alphabet has size $\chi(H_D)$ (infinity if a loop occurs). For $q\ge1$, put $C_G(q)=\min_{|Q_D|\le q}\chi(H_D)$ and let $F_G(n,q)$ be the analogous minimum on the induced subgraph $G_{\le n}$ of words of length at most $n$.

For each fixed $q$, the entire quotient can be recovered on an effective finite length cutoff. Appendix~\ref{app:resource}, Equation~\ref{eq:quotient-cutoff}, gives the explicit bound, including the rational case. Thus the optimal coloring cost for a fixed state budget is effectively computable.

Consequently ordinary and regular $k$-colorability respectively mean
\[
 \forall n\,\exists q\ (F_G(n,q)\le k),\qquad
 \exists q\,\forall n\ (F_G(n,q)\le k).
\]
For the first equivalence, any coloring on a finite fragment is implemented there by a finite prefix-tree automaton, and compactness extends the finite color bound to $G$. For the second, the cutoff gives one machine and output map valid globally; the converse follows by restriction. The automaton in the first formula may depend on $n$; $q$ counts states, not output labels. The inner test in the first formula reduces to finite graph coloring, and that in the second to the effective cutoff. Taking an existential color bound proves the respective $\Sigma^0_2$ and $\Sigma^0_1$ upper bounds. Appendix~\ref{app:resource} derives the quantitative resources from the same quotient reconstruction.

\paragraph*{Common history calculus.}\label{sec:history-calculus}
Let $R$ be synchronous automatic on a regular domain $C$. Padded local tests, used in all three reductions, validate delimited right-padded fields and run the membership and step automata, ignoring common trailing pads. Fixed packing and resetting at matching delimiters preserve regularity. Every finite walk fits some width; width restriction deletes but never creates steps.

\emph{Finite path levels.} For regular $A$, the sets $R^j[A]$ and $(R^{-1})^j[A]$ are effectively regular by iterated projection. If all directed walks have at most $T$ edges, $x\mapsto\max\{j\le T:x\in R^j[C]\}$ is a regular $(T+1)$-coloring of the symmetrized relation: every edge increases this rank. No determinism is needed.

\emph{Short successors and coherent terminal ranks.} If $R$ has an $N$-state convolution automaton, every nonsink $u$ has a successor of length at most $|u|+N$ (pump a repeated state in the output-only tail of a shortest successor). For a partial function this bounds every step. Let $A$ be designated sinks. Suppose, separately at every configuration, all maximal runs have the same first-hit time of $A$, with $\infty$ for no hit. This is automatic for a partial function. The common value satisfies
\[
 d_A(x)=1+d_A(y)\quad(xRy),\qquad 1+\infty=\infty,
\]
since prepending the edge to any maximal continuation from $y$ gives one from $x$. Thus $D_j=\{x:d_A(x)=j\}=(R^{-1})^j[A]$ is regular for regular $A$, and $H=\bigcup_jD_j$ is invariant on edges (not necessarily regular). For a width-restricted partial function use only retained designated accepting sinks: overflow is not acceptance. For $A$ the logical sinks, the coherence condition is uniform duration; along an infinite-duration run shortest successors give the bound $|s|+iN$ at step $i$. No single width for the infinite run is asserted.

\section{Clique boundedness: encoding computation length}\label{sec:cliques}
The upper bound for boundedness simply searches for a missing clique size. For hardness we encode a computation prefix as a clique. The issue is that all pairs of rows, not merely consecutive rows, must be adjacent. Nested blocks provide enough room to realize these pairwise requirements simultaneously, while their decreasing size forces any clique to follow a computation.

Let $I\subseteq C\subseteq D^*$ be regular, $R\subseteq C^2$ synchronous automatic, and $a\ge1$ fixed. A row consists of slots, each a header followed by a configuration in $C$ and any number of fresh right pads. Empty payloads (when in $C$) and zero capacities are legal: a slot still has its header, and proper containment is counted in slots, not in payload letters. Headers mark an outside position, a block start or a continuation. A continuation requires an active block; a new start closes the old block, so blocks can touch. Some block must have all payloads in $I$.

Write $x\prec y$ if slot boundaries agree and every block of $x$ contains at least $a$ distinct whole blocks of $y$, each properly contained and satisfying $c_x(t)R c_y(t)$ at every slot $t$ of that child. Either endpoint may be shared. Other overlaps are immaterial. Symmetrize to obtain $G_a$.

\begin{theorem}[Walk transfer]\label{thm:walk}
For each $n\ge1$ the following are equivalent: an $R$-walk from $I$ on $n$ configurations, a directed path on $n$ rows, and an $n$-clique. The three invariants of $G_a$ equal the supremum of these $n$, with empty supremum zero. The effective construction preserves edge length even for variable-length, nondeterministic steps.
\end{theorem}
\begin{proof}
\emph{Finite recognition.} Use the padded local tests above for $I$ and $R$, including empty configurations. Keep flags for the current all-initial block and any earlier success. Within each parent, count successful children up to $a$. Start testing only at a child start, require its end by the parent end, and record whether a parent slot lies before or after it. At a shared cut, close old child and parent blocks before starting new ones; retain a flag for whether the child started inside the parent and whether at least one parent slot lies outside it. Count the child only if it closes within that parent and all slot tests passed. A proper child sharing either boundary is thus allowed, but one crossing the parent boundary or equal to the parent is not counted. Process the end-of-word sentinel by the same closing rule.

\emph{Claim 1 (strict descent).} Let $\mu(x)$ be the least number of slots in a block of $x$. Every legal row has a block, and a block contains at least one slot, even if its payload is empty. A shortest parent in $x$ has a proper child in $y$, so $x\prec y$ implies $\mu(y)<\mu(x)$.

\emph{Claim 2 (clique $\Rightarrow$ path $\Rightarrow$ walk).} By Claim~1 a clique has distinct minimum sizes. Sort by decreasing $\mu$: every pair is oriented forward, in particular the consecutive pairs form a directed path. From an all-initial block of the first row choose one tested child at each step. The blocks form a nested nonempty sequence. A slot in the last block belongs to every chosen block, and its payloads are an $R$-walk starting in $I$. This argument requires no consistency between different child choices beyond nesting.

\emph{Claim 3 (walk $\Rightarrow$ clique).} Take $c_0,\ldots,c_{n-1}$ on a walk. Index slots lexicographically by $\{0,\ldots,a\}^n$ and use the largest payload length as capacity for this witness only. For row $i=1,\ldots,n$, mark a separate block of extensions for each length-$i$ prefix ending in a nonzero digit. At $z$ put $c_s$ where $s$ counts nonzero digits strictly before $i$. The prefix $0^{i-1}1$ gives an all-initial block in row $i$. For any $i<j$, extend each parent prefix by $j-i-1$ zeros and one of $1,\ldots,a$. The resulting $a$ disjoint proper child blocks all increase the payload index by exactly one, independently of the remaining digits. Thus the same rows realize every pair. Figure~\ref{fig:nested} shows the simultaneous realization for $a=1,n=3$.

\emph{Exact invariants.} For a finite positive supremum $n$, the oriented row graph has walk length at most $n-1$ by strict descent and Claim~2. The finite path-level coloring of Section~\ref{sec:history-calculus} uses $n$ regular colors. The matching clique, and the empty and unbounded cases, follow from the equivalences.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.0cm,y=0.65cm,font=\small]
\foreach \z [count=\i from 0] in {000,001,010,011,100,101,110,111} {\node at (\i+.5,4.03) {\texttt{\z}};}
\foreach \y/\i in {3/1,2/2,1/3} {\node[anchor=east] at (-.12,\y+.35) {row $\i$}; \foreach \x in {0,...,7} {\draw[gray!55] (\x,\y) rectangle (\x+1,\y+.7);}}
\foreach \x/\y/\w/\c in {4/3/4/0,2/2/2/0,6/2/2/1,1/1/1/0,3/1/1/1,5/1/1/1,7/1/1/2} {
 \fill[blue!9] (\x,\y) rectangle (\x+\w,\y+.7);
 \draw[blue!70!black,thick] (\x,\y) rectangle (\x+\w,\y+.7);
 \foreach \j in {1,...,\w} {\node at (\x+\j-.5,\y+.35) {$c_{\c}$};}}
\draw[very thick,-{Stealth[length=1.8mm]}] (9,3.35)--(9,2.35);
\draw[very thick,-{Stealth[length=1.8mm]}] (9,2.35)--(9,1.35);
\draw[very thick,-{Stealth[length=1.8mm]}] (9.1,3.35) to[bend left=45] (9.1,1.35);
\foreach \y/\i in {3.35/1,2.35/2,1.35/3} {\node[circle,fill=white,draw,inner sep=1.5pt] at (9,\y) {\i};}
\end{tikzpicture}
\caption{Three rows from the walk $c_0Rc_1Rc_2$ ($a=1$). Outlined blocks follow the nonzero-ending prefix rule; unoutlined slots have omitted payloads. For $1\prec2$ use child $11*$; for $1\prec3$ use $101$; for $2\prec3$ use $011$ and $111$, one child per parent. Thus all three pairs are edges, not merely successive pairs.}\label{fig:nested}
\end{figure}

\paragraph*{Machine convention.}
Use a deterministic one-sided tape with a marked head, starting on one blank cell. Retain visited cells. The one-step relation is automatic: away from the marked neighborhood the two words agree, an attempted left move at zero stays there, and moving right off the window pairs one external pad with a new marked blank. Only finitely many local patterns occur. The first $n$ configurations have length at most $n$.

\begin{lemma}\label{thm:bcl}
$\BCL$ is $\Sigma^0_1$-complete even on binary length-preserving graphs. On halting after $T$ steps all three invariants are $T+1$; otherwise they are infinite.
\end{lemma}
\begin{proof}
Use the singleton start and the one-step relation in Theorem~\ref{thm:walk}, then Lemmas~\ref{lem:upper} and~\ref{lem:binary}. No compiler needs $T$.
\end{proof}

\section{Regular colorability: finite-state collisions}\label{sec:shifted}
The preceding reduction makes all three invariants grow together. To separate regular from ordinary colorability, we need a different obstruction. We construct a graph that always has a computable two-coloring, but in an infinite computation two adjacent words become indistinguishable to any proposed finite automaton. Termination, by contrast, supplies finite regular tests for remaining run lengths.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.92cm,y=.55cm,font=\small]
\node[anchor=east] at (-.08,2.4) {$x$}; \node[anchor=east] at (-.08,.9) {$y$};
\foreach \x/\w/\t in {0/1.3/{$\blank^a$},1.3/1.7/{$X_0$},3/1.7/{$X_1$},4.7/1.7/{$X_2$},6.4/2.5/{$\blank^{|Y_2|+b}$}} {\draw[fill=blue!7] (\x,2) rectangle (\x+\w,2.8);\node at (\x+.5*\w,2.4) {\t};}
\foreach \x/\w/\t in {0/3/{$\blank^{a+|X_0|}$},3/1.7/{$Y_0$},4.7/1.7/{$Y_1$},6.4/1.7/{$Y_2$},8.1/.8/{$\blank^b$}} {\draw[fill=orange!9] (\x,.5) rectangle (\x+\w,1.3);\node at (\x+.5*\w,.9) {\t};}
\foreach \x in {3.85,5.55}{\draw[-{Stealth[length=1.8mm]},thick] (\x,1.3)--(\x,2);}
\node[font=\scriptsize] at (2.15,1.65) {initial}; \node[font=\scriptsize] at (7.25,1.65) {full};
\node[anchor=west] at (0,-.15) {True run: $X_i=Y_i$, $|X_i|=d=n+3$};
\node[anchor=west] at (0,-.78) {$\blank^a U\blank^{a+d}\quad\text{vs.}\quad\blank^{a+d}U\blank^a$};
\node[anchor=west] at (0,-1.4) {DFA collision: $\alpha(\blank^a)=\alpha(\blank^{a+d})$ when $a$ is past the preperiod and $p\mid d$.};
\end{tikzpicture}
\caption{Shifted rows, illustrated for $n=2$. Arrows mark the tests $Y_i\to X_{i+1}$; the first and last unmatched rows are initial and full. The lower lines describe the equal-width true-run witness for a general $n$, chosen to suit the observer period $p$; $\alpha$ is its DFA transition morphism. Segment widths are schematic, not a restriction on unrelated rows.}\label{fig:shift}
\end{figure}

\begin{lemma}[Shifted rows]\label{thm:bip}
For any synchronous automatic partial function $R$ on a regular configuration domain $C$ and start $s\in C$, one can effectively construct a length-preserving graph $H_M$ with a uniformly computable ordinary two-coloring. Termination gives a regular two-coloring. An infinite run excludes every finite regular coloring.
\end{lemma}
\begin{proof}
\emph{Row encoding.} Take $B\ge\max(1,|s|,N)$ for the step automaton's state count $N$. By the common history calculus, shortest successors grow by at most $B$ (all successors in the functional case). Each row has two delimiters and $W\ge1$ column letters, each a $B$-tuple of padded configuration letters paired with one clock bit. Its word length is $W+2$. Tick $i$ has clock $1^{i+1}0^{W-i-1}$, $0\le i<W$. Initial means payload $s$ and tick zero; full means $i=W-1$, hence length $i+3$. Write $Y\to X$ for equal width, an $R$-step and a tick increment. These are padded local tests with a fixed packing and an extra unary clock track.

Use all words as vertices and a fresh exterior blank $\blank$. Symmetrize the pairs
\[
 x=\blank^a X_0\cdots X_n\blank^{|Y_n|+b},\qquad
 y=\blank^{a+|X_0|}Y_0\cdots Y_n\blank^b
\]
with $a,b,n\ge0$, $X_0$ initial, $Y_n$ full, $Y_i\to X_{i+1}$ for $i<n$. Figure~\ref{fig:shift} illustrates the alignment. 
The scanner reads the following five phases in order; only the middle phase repeats (possibly zero times).
\begin{center}
\begin{tabular}{@{}llp{.48\linewidth}@{}}
\toprule
Phase & Aligned fields $(x,y)$ & Local test \\
\midrule
Prefix & blanks / blanks & Exterior blanks only \\
Initial & $X_0$ / blanks & Valid row, payload $s$, tick zero \\
Repeat & $X_{i+1}$ / $Y_i$ & Matching delimiters, valid rows, $R$-step and tick increment \\
Final & blanks / $Y_n$ & Valid row, full clock \\
Suffix & blanks / blanks & Exterior blanks only \\
\bottomrule
\end{tabular}
\end{center}
Each phase uses the padded local tests; the repeated phase resets them at each pair of closing delimiters. Neither $n$ nor unbounded row widths are stored: the number of paired rows is enforced by the scan itself. Only paired widths agree. The phase change from initial to final is allowed when $n=0$. Swapping the two tracks gives the symmetric relation. Rows parse uniquely, and the first unmatched row makes the endpoints distinct, so the relation is automatic and loop-free.

\emph{A. A uniformly computable ordinary two-coloring.} For $n+1$ rows put $d=n+3$ and let $f_i(Z)=|Z|$ if its tick is $i$, and $d$ otherwise. Define $S(z)$ as the leading blank count plus the sum of $f_i$ over its rows. On a displayed edge, equal paired widths and tick increments give $f_{i+1}(X_{i+1})=f_i(Y_i)$; initialization gives $f_0(X_0)=|X_0|$, and fullness gives $f_n(Y_n)=d$ (also the default if its tick differs from $n$). Consequently
\[
 S(y)-S(x)=|X_0|-f_0(X_0)+f_n(Y_n)=d.
\]
The coloring $\lfloor S(z)/d\rfloor\bmod 2$ flips on each edge. Give malformed isolated words zero. For bounded $n$ it is regular by counting modulo $2d$ and capping index and tick tests.

\emph{B. Infinite run: every finite observer fails.} For any proposed output DFA choose $a$ past the preperiod of its blank transformation and $n\ge1$ with $n+3$ divisible by its period. On an infinite run the configuration at tick $i\le n$ has length at most $|s|+iB\le B(n+1)$, so the first $n+1$ configurations fit width $n+1$. Let $U$ be those rows with correct ticks. Then
$\blank^a U\blank^{a+d}$ and $\blank^{a+d}U\blank^a$
are adjacent. Since $\blank^a$ and $\blank^{a+d}$ induce the same transformation, the words have the same output, a contradiction.

\emph{C. Finite run: a regular two-coloring.} Suppose the run ends after $t$ steps. Use the bounded rule for $n\le t$. For $n>t$ use the coherent ranks $D_j$ of Section~\ref{sec:history-calculus}, with $A=C\setminus\operatorname{dom}R$ in the logical system, not the width restriction. Thus $u\in D_{j+1}\iff v\in D_j$ on every actual step $uRv$, and overflow never creates membership in $D_0$. For a word $z$ with rows $Z_i$, let $k(z)$ be the largest $0\le k\le t+1$ such that the payload of $Z_i$ belongs to $D_{t-i}$ for all $i<k$. Color by $k(z)\bmod2$. The initial row passes $D_t$; for $0\le i<t$, the test on $Y_i$ agrees with that on $X_{i+1}$. If all these tests pass, $Y_t$ fails $D_0$ since it has a successor ($t<n$). Thus $k(x)=1+k(y)$, including when the test list is exhausted. These bounded tests are regular, also for $t=0$.
\end{proof}

\begin{corollary}[Branching with uniform duration]
The dichotomy still holds for an automatic relation if, from each configuration separately, all maximal runs have the same duration in $\N\cup\{\infty\}$. Branching may be infinite.
\end{corollary}
\begin{proof}
Apply the two parts of the common history calculus: shortest successors supply the infinite-run witness in B, while coherent ranks for the logical sinks give exactly the tests in C. The proof of A is unchanged. The row and edge automata retain the full branching relation, not just the shortest-successor subrelation.
\end{proof}
\begin{remark}
Merging is harmless. Even with branching the positive argument works for any finite list of regular tests satisfying the displayed step equivalence, $s\in D_t$, and no exit from $D_0$. For the negative argument it suffices that for every positive period $p$ some $n$-step prefix fits width $n+1$ and satisfies $p\mid n+3$. Existential inverse images alone fail under branching: if $u$ leads both to a sink and to a nonsink, $u\in D_1$ need not imply that each successor lies in $D_0$.
\end{remark}

\begin{corollary}\label{cor:firststrict}
$\RC$ and diagonal $\RS$ are $\Sigma^0_1$-hard even with the promised ordinary two-coloring. There is a binary length-preserving graph with $\chi=2$ and $\crg=\infty$.
\end{corollary}
\begin{proof}
Apply the lemma to the tape model above and Lemma~\ref{lem:binary}. The quotient criterion proved in Section~\ref{sec:prelim} transfers regular colorability to diagonal separation. An infinite run gives the strict witness. The ordinary program is supplied uniformly, without deciding validity of arbitrary promises.
\end{proof}

\section{Exact chromatic-number encoding}\label{sec:fincol}
To separate ordinary finite colorability from clique boundedness, we need large chromatic number without large cliques. The target of this section is the event-count formula $\chi(G_{e,r})=\max(2,|W_e|)$. Three ingredients serve distinct purposes: an odd-sum product amplifies an odd cycle without reducing odd girth; complete palettes cap the color demand; and automatic switches activate precisely the required enumeration thresholds. We establish these ingredients in that order, then combine them in Corollary~\ref{thm:events}. The general template language also supports the extensions in Appendix~\ref{sec:transfer}, but no regular-transfer theorem is needed for the event count.

\subsection{The odd-sum product and chromatic amplification}
The two requirements on the product are independent: amplify the chromatic demand of an odd cycle and preserve its odd girth. Cartesian powers cannot amplify chromatic number (sum factor colors modulo their common bound), and categorical powers project to a factor. Strong powers already contain a $K_4$ on two copies of an edge. These familiar products therefore do not substitute for the two properties used together here.
For nonempty simple graphs $B_1,\ldots,B_m$, $m\ge1$, let $P(B_1,\ldots,B_m)$ have vertex set $\prod_i V(B_i)$. Join $x$ and $y$ if every coordinate is equal or adjacent in its factor and an odd number of coordinates differ. Write $P_m(B)$ when all factors are $B$. This is the NEPS with basis $\{\beta\in\{0,1\}^m:\sum_i\beta_i\equiv1\pmod2\}$, the classical odd sum \cite{CvetkovicSimic,CvetkovicDoobSachs}. It differs from the XOR product \cite{AlonLubetzky}, where nonadjacent unequal coordinates may be allowed. Let $\operatorname{og}(B)$ denote the length of a shortest odd cycle, with value $\infty$ for bipartite graphs. The following properties, rather than the definition of the product, are what the reduction requires. We give a self-contained shift-graph proof for the application to the automatic event-count construction, without asserting that the general product properties have not appeared elsewhere.

\begin{theorem}[Odd-coordinate amplification]\label{lem:oddgirth}\label{lem:amplify}
\begin{enumerate}
\item For nonempty simple factors,
\[\operatorname{og}(P(B_1,\ldots,B_m))=\min_i\operatorname{og}(B_i).\]
\item If a simple graph $B$ contains an odd cycle, then $\sup_{m\ge1}\chi(P_m(B))=\infty$.
\end{enumerate}
In particular, powers of a nonempty bipartite graph are bipartite, while powers of a nonbipartite graph have unbounded chromatic demand without decreasing odd girth.
\end{theorem}
\begin{proof}
\emph{Part 1: preserve odd girth.} Each factor embeds by fixing the other coordinates. An odd closed walk in the product changes an odd total number of coordinates with multiplicity. Some coordinate changes an odd number of times, giving after deletion of stationary steps an odd closed walk and hence an odd cycle no longer than the original walk.

\emph{Part 2: amplify chromatic demand via shift graphs.} Fix a cycle $C_\ell$ of odd length $\ell$ in $B$, with cyclic labels $0,\ldots,\ell-1$, and put $k=\ell-1$. The generalized shift graph on increasing $k$-tuples from $[N]$ joins each $(a_1,\ldots,a_k)$ to $(a_2,\ldots,a_{k+1})$ with $a_1<\cdots<a_{k+1}$; see \cite{EHshift}.
Map a tuple into $C_\ell^N$ by sending coordinate $j$ to $0$ if $j$ is absent, and to the position of $j$ otherwise. A shift edge changes precisely $\ell$ coordinates: positions $1$ through $k$ move down by one, and the incoming coordinate moves from $0$ to $k$. All these changes are cycle edges. Thus the map is a homomorphism into $P_N(B)$ (Figure~\ref{fig:oddproduct}); it is injective, but inducedness is not needed.

\emph{Unbounded color demand.} A proper $q$-coloring of the shift graph on $k$-tuples gives a coloring of the shift graph on $(k-1)$-tuples by the set of colors seen among their right extensions. Indeed, for adjacent shorter tuples in shift order, the color of their concatenation with overlap belongs to the first set. If it belonged to the second, a right extension of the second tuple of that color would form a monochromatic shift edge. Thus the two sets differ. This uses at most $2^q$ colors. The shift graph on one-element tuples is $K_N$. Iteration shows that $N$ greater than the $(k-1)$-fold iteration of $t\mapsto2^t$ at $q$ suffices to exclude $q$ colors. The homomorphism therefore proves the claim.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.72cm,y=.66cm,font=\small]
\foreach \i in {0,...,4} {\node[circle,draw,inner sep=2pt] (c\i) at ({90-72*\i}:1.02cm) {$\i$};}
\foreach \i/\j in {0/1,1/2,2/3,3/4,4/0} {\draw (c\i)--(c\j);}
\node[font=\scriptsize] at (0,-2) {$B=C_5$};
\foreach \j in {1,...,6} {\node[font=\scriptsize] at ({2+\j},1.85) {$\j$};}
\node[anchor=east] at (2.45,1) {$x$};
\node[anchor=east] at (2.45,0) {$y$};
\node[anchor=east] at (2.45,-1) {$z$};
\foreach \j/\a/\b/\c in {1/1/0/0,2/2/1/1,3/0/0/0,4/3/2/3,5/4/3/4,6/0/4/0} {
  \draw[gray!65] ({1.55+\j},.65) rectangle ({2.45+\j},1.35);
  \node at ({2+\j},1) {$\a$};
  \ifnum\a=\b \def\shade{white}\else\def\shade{blue!12}\fi
  \draw[fill=\shade] ({1.55+\j},-.35) rectangle ({2.45+\j},.35);
  \node at ({2+\j},0) {$\b$};
  \ifnum\a=\c \def\shade{white}\else\def\shade{orange!15}\fi
  \draw[fill=\shade] ({1.55+\j},-1.35) rectangle ({2.45+\j},-.65);
  \node at ({2+\j},-1) {$\c$};
}
\node[anchor=west,align=left,font=\scriptsize] at (8.65,0) {5 changes (odd)\\$xy\in E(P_6(B))$};
\node[anchor=west,align=left,font=\scriptsize] at (8.65,-1) {2 changes (even)\\$xz\notin E(P_6(B))$};
\node[anchor=west,font=\scriptsize] at (2.5,-2) {Shift edge: $(1,2,4,5)\longrightarrow(2,4,5,6)$.};
\end{tikzpicture}
\caption{Odd-coordinate adjacency and the shift-graph map for $C_5$. Shaded entries differ from $x$; all changes follow cycle edges, including $0\to4$ at coordinate six of $y$. The shift edge therefore maps to an edge with five changes. In contrast $z$ changes only the first two coordinates, so $x,z$ are not adjacent.}\label{fig:oddproduct}
\end{figure}

\subsection{Palette graphs and admissible tuples}
The concrete construction below attaches a complete graph $K_n$ to a switch. Think of its size $n$ as the largest color demand that this slot can impose. We first give the product test in a form that also accommodates the more general palettes of Appendix~\ref{sec:transfer}. Readers concerned only with the event count may take all palettes to be complete.
Attach to each nonempty simple graph $B_\lambda$ a nonempty simple palette $L_\lambda$, possibly infinite. Put $n(\lambda)=\chi(L_\lambda)$, using $\infty$ as above. Keep distinct keys disjoint. Choose \emph{any} family $\mathcal W$ of nonempty finite key tuples. For each tuple include the entire layer
\[
 P(B_{\lambda_1},\ldots,B_{\lambda_m})\times L_{\lambda_1}\times\cdots\times L_{\lambda_m},
\]
where $\times$ requires adjacency in every factor. Write $\mathcal P(B)$ for their disjoint union. A slot consists of a base vertex $u$ and a palette vertex. Fix $k\ge2$. Call a key large if $n(\lambda)>k$ and put $S_{>k}=\bigsqcup_{n(\lambda)>k}B_\lambda$.

For a finite nonempty simple graph $F$ and $k\ge1$, let $T_F=K_k^F$ be the classical exponential graph \cite{FoniokTardif}. Its vertices are functions $V(F)\to[k]$, adjacent when their values differ across every ordered edge of $F$. A loop in $T_F$ is precisely a $k$-coloring of $F$.

\begin{lemma}[Template extraction and complete-palette product]\label{lem:complete-product}
For a nonempty graph $A$ (loops allowed) and finite nonempty simple $F$, a $k$-coloring of $A\times F$ is equivalent to a homomorphism $A\to T_F$. If $A$ has a regular word domain and the product uses fixed pairwise prefix-incomparable tags $t_j$, $j\in V(F)$, regular colorings correspond to homomorphisms with regular fibers.
In particular, for simple $A$ and $n\ge1$,
\[
 \chi(A\times K_n)=\min(\chi(A),n),\qquad
 \crg(A\times K_n)=\min(\crg(A),n)
\]
where the second equality uses the indicated regular encoding.
\end{lemma}
\begin{proof}
Curry a coloring $c$ to the vector $v(x)(j)=c(x,j)$; the edge tests on $A\times F$ are exactly the exponential-graph adjacency tests. Evaluation gives the converse. A vector fiber for a prescribed $f$ is the intersection of $V(A)$ with the finitely many left quotients $t_j^{-1}C_{f(j)}$, where $C_a$ is color class $a$; conversely take finite unions of tagged fibers. Thus regularity is preserved.

For $F=K_n$ and $k<n$, every vector repeats a color. Assign the first repeated color to each vector. Adjacent vectors cannot share a repeated color, since distinct labels realizing it would violate an edge test. Hence $T_F$ is $k$-colorable and the vector map extracts a $k$-coloring of $A$, regular when its fibers are regular. For $n\le k$ the palette projection suffices; the base projection gives the other upper bound. This proves both equalities for all finite budgets and hence also for infinite chromatic numbers.
\end{proof}
A product of complete palettes of sizes $n_1,\ldots,n_m$ maps to and receives a homomorphism from $K_{\min_i n_i}$ by projection and diagonal inclusion. The ordinary chromatic number of a fixed layer is therefore $\min(\chi(P(B_{\lambda_1},\ldots,B_{\lambda_m})),\min_i n_i)$.

\paragraph*{Amplification test.}
For a graph $H$ possibly with loops, use the odd-coordinate test with a chosen odd set of positions requiring edges of $H$ and equality elsewhere; a loop may be used as an edge at a chosen position. For simple $H$ this is exactly $P_m(H)$. Insert each $j\in V(F)$ via template homomorphisms into the palettes of all positions. The resulting color vector must be representative-independent, and every chosen coordinatewise change must lift to actual base edges in one admitted layer, with equality elsewhere. Indeed, inserting $j,j'$ on the two lifted tuples gives a layer edge whenever $jj'\in E(F)$, so their colors differ. Thus the vectors define a homomorphism to $T_F$. If $\chi(F)>k$, any loop of $H$ is impossible by the one-position loop test. If such maps exist at unbounded arities with $|V(F)|$ uniformly bounded, $H$ is bipartite by Theorem~\ref{lem:amplify} and the bound $\chi(T_F)\le k^{|V(F)|}$. For an odd cycle of length $\ell$ in $H$, a single arity exceeding the $(\ell-2)$-fold exponential bound at $k^{|V(F)|}$ suffices; for $F=K_{k+1}$ the repeated-color rule improves its input to $k$.

\begin{lemma}[Ordinary palette threshold]\label{lem:palette-threshold}
Fix $k\ge2$. Assume that for each large key $\lambda$ there is a bound $b_\lambda$ such that, for every $M$, an allowed tuple contains at least $M$ copies of $\lambda$ and admits a graph $F$ of order at most $b_\lambda$ with $\chi(F)>k$ mapping homomorphically to every palette in the tuple. In particular, unbounded pure repetitions of each large key suffice by coloring compactness. Then
\[
 \chi(\mathcal P(B))\le k\iff\chi(S_{>k})\le2.
\]
\end{lemma}
\begin{proof}
If the tail is bipartite, color a layer by a small palette in its first small slot, or, if all slots are large, sum their base two-colors modulo two. An edge preserves the chosen branch and flips the parity in the latter case.
Conversely, fix a large key. In each witnessing tuple vary the base vertices at its $m$ occurrences and fix one vertex at every other position. Insert the template images at all positions. This gives the vectors of the amplification test with $H=B_\lambda$; lifts are literal base changes, and $m$ is unbounded. Thus each large base is bipartite, as is their disjoint union.
\end{proof}

\subsection{Clock-free automatic odd-cycle switches}
Fix $r\ge2$. On input $(e,n)$ with $n\ge1$, one fixed deterministic universal interpreter (with $r$ fixed) takes $r$ stationary steps and then searches by dovetailing for $n$ distinct outputs in the range $W_e$ of program $e$. It halts exactly on success. Encode the delay by private stages $0,\ldots,r-1$ and all subsequent states by stage $r$. Only halting states accept, and they have no successor.

Each finite-width layer has an immutable key
\[
   {\tt head}\;{\tt mark}^n\;{\tt delim}\;{\tt data}(e)\;{\tt pad}^{b},
   \qquad b\ge0,
\]
of length $w$, with a typed canonical binary data field. The interpreter reads $e$ as program data, not as part of its finite control; $n$ is the unary threshold. Store one work column per key letter, folding a two-sided tape if necessary. The unique start $s$ copies the input with spare columns blank by a columnwise test. Admit all syntactically legal configurations. Restrict the logical steps to the given width, as in the shared simulation convention; overflow is not acceptance, and every finite true prefix fits with sufficient padding. Format, start, acceptance and equal-key steps are synchronous tests by locality.

Subdivide each enabled $x\to y$ by a midpoint $m_x$ named by its tagged source (one incidence if $x=y$), and join $s$ to all accepting configurations of its key. These switches $B_{e,n,w}$ are uniformly automatic: project the step test for midpoint validity and use equality or succession for incidences. An accepting run gives the following odd closed walk (with $m_{x_i}$ the subdivision vertices):
\[
 s=x_0\;--\;m_{x_0}\;--\;x_1\;--\;\cdots\;--\;x_t\;--\;s .
\]

\begin{lemma}[Acceptance as an odd-cycle obstruction]\label{lem:switch}
Each switch has odd girth at least $2r+1$. It is bipartite exactly when no accepting vertex is reachable by forward steps from $s$. Consequently if $n>|W_e|$ every available width yields a bipartite switch, whereas if $n\le |W_e|$ some width yields an odd cycle.
\end{lemma}
\begin{proof}
\emph{Odd-girth bound.} Send $x$ to $2d(x)$ and $m_x$ to $2d(x)+1$, modulo $2r+1$. Every incidence changes this residue by $\pm1$, since a step preserves or increments the stage. Star edges do so as well, since acceptance requires stage $r$. An odd closed walk projects to a sum of an odd number of signs that is zero modulo $2r+1$ but not zero as an integer. Its length is at least $2r+1$.

\emph{Exact acceptance test.} Apply the common history calculus to the width-restricted partial function, with $A$ the designated accepting configurations. Its $H(x)$ is invariant on every retained step, including unreachable ones, and overflow is not acceptance. If $H(s)$ fails, color each original vertex by the truth value of $H$ and each midpoint by the opposite value of its source. Every incidence and every star edge changes color. If $H(s)$ holds, the accepting computation produces an odd closed walk by traversing its subdivisions and returning along the star. This proves the equivalence, even with unreachable configurations, merging paths, and directed cycles. The assertions about widths now follow from the search and padding properties.
\end{proof}

Let $G_{e,r}$ be the palette-layer graph defined above for all positive arities, bases $B_{e,n,w}$ and palettes $K_n$. Delimit each slot and mark one of its $n$ key marks on a separate label track. This gives unique parsing, regular bounded-palette-size and fixed-label tests, and synchronous erasure and fixed-label insertion. On each aligned slot pair check equal keys, distinct labels and equal or adjacent base vertices. Accept an odd count of adjacent pairs. The scanner resets at delimiters except for this parity bit, never comparing keys between different slots. Thus the graph is automatic and length-preserving. Figure~\ref{fig:event} summarizes the acceptance-to-color mechanism. Projection of each fixed-key-vector layer to its odd-coordinate product gives odd girth at least $2r+1$ by Theorem~\ref{lem:oddgirth} and Lemma~\ref{lem:switch}. Apply Lemma~\ref{lem:binary}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\node[draw,rounded corners=2pt,align=center,text width=2.2cm,minimum height=1.0cm] (a) at (0,0) {enumerate $W_e$\\threshold $n$};
\node[draw,rounded corners=2pt,align=center,text width=2.6cm,minimum height=1.0cm] (b) at (3.4,0) {switch $B_{e,n,w}$\\subdivide steps};
\node[draw,rounded corners=2pt,align=center,text width=3.2cm,minimum height=1.0cm] (c) at (7.35,0) {odd-coordinate powers\\$P_m(B)\times\prod_{i=1}^m K_n$};
\draw[->,thick] (a)--(b); \draw[->,thick] (b)--(c);
\node[align=center,anchor=north,font=\scriptsize] at (3.4,-.62) {$n>|W_e|$: all widths bipartite\\$n\le |W_e|$: some width nonbipartite};
\node[align=center,anchor=north,font=\scriptsize] at (7.35,-.62) {amplify, then truncate\\at palette size $n$};
\foreach \x/\t in {0/{$s$},1/{$x_1$},2/{$x_2$},3/{$x_t$}} {\node[circle,draw,inner sep=2pt] (v\x) at (\x,-2.3) {\t};}
\foreach \x in {.5,1.5} {\fill (\x,-2.3) circle (1.7pt);}
\draw (v0)--(.5,-2.3)--(v1)--(1.5,-2.3)--(v2);\draw[dotted,thick] (v2)--(v3);
\draw[blue!70!black,thick] (v3) to[bend left=40] node[below,font=\scriptsize] {acceptance edge} (v0);
\node[align=center] at (6.8,-2.55) {$\chi(G_{e,r})=\max(2,|W_e|)$\\$\omega_{\mathrm{fin}}(G_{e,r})=2,\quad\operatorname{og}(G_{e,r})\ge2r+1$};
\end{tikzpicture}
\caption{Event-count mechanism. The switch sketch is an accepting path (small dots are subdivision vertices) closed by the acceptance edge. The odd-coordinate powers amplify an odd cycle without reducing odd girth; complete palettes cap each layer. The displayed color formula uses infinity for an infinite range.}\label{fig:event}
\end{figure}

\begin{corollary}[Exact event-count encoding]\label{thm:events}
For every fixed integer $r\ge2$ there is a computable map from c.e. indices $e$ to binary length-preserving simple automatic graphs $G_{e,r}$, of odd girth at least $2r+1$, such that
\[
 \om(G_{e,r})=2,\qquad
 \chi(G_{e,r})=\begin{cases}
 \max(2,|W_e|),& W_e\text{ finite},\\
 \infty,& W_e\text{ infinite}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
For $k\ge2$ the allowed pure repetitions and complete palettes satisfy Lemma~\ref{lem:palette-threshold}. Its tail is bipartite exactly when $|W_e|\le k$: if so every switch with $n>k$ is bipartite, and otherwise the threshold $n=k+1$ gives a nonbipartite switch at some width by Lemma~\ref{lem:switch}. Consequently $\chi(G_{e,r})\le k$ exactly when $|W_e|\le k$. A compulsory step gives an edge at palette size $n=2$ for a sufficiently wide switch, even if the range is empty; the odd-girth bound excludes triangles. This yields the formula, including the infinite-range case, and clique number exactly two. The compiler uses only $e,r$, never the actual range size, witnessing width or arity.
\end{proof}
\subsection{Completeness and fixed-color consequences}
Let $\mathsf{FIN}=\{e:W_e\text{ is finite}\}$. Recall its $\Sigma^0_2$-completeness. For completeness, for a predicate $\exists a\,\forall b\,R(e,a,b)$ with $R$ decidable, at stage $s$ enumerate the least $a\le s$ satisfying $R(e,a,b)$ for all $b\le s$, or $s+1$ if none exists. If a witness exists, the enumerated sequence eventually stabilizes at the least witness and has finite range; otherwise each fixed bound is eventually exceeded and its range is infinite. Membership in $\mathsf{FIN}$ itself has a $\Sigma^0_2$ definition by bounding every value enumerated at every stage.

\begin{lemma}[Second-level completeness]\label{thm:fincol}
Ordinary finite colorability of word-automatic graphs is $\Sigma^0_2$-complete. For every fixed $r\ge2$, completeness holds already on binary length-preserving simple automatic graphs of clique number two and odd girth at least $2r+1$.
\end{lemma}
\begin{proof}
By Corollary~\ref{thm:events}, $e\in\mathsf{FIN}$ iff $G_{e,r}\in\FC$. The matching upper bound is the compactness test of Section~\ref{sec:obsquotient}. The restrictions are decidable by regular tests and fixed-size tests for edges, triangles and short odd cycles.\end{proof}

\begin{corollary}\label{cor:fixedordinary}
On the restricted class of Lemma~\ref{thm:fincol}, ordinary $k$-colorability for each fixed $k\ge2$ is $\Pi^0_1$-complete. Moreover, on length-preserving automatic graphs, ordinary finite colorability is equivalent to existence of a computable ordinary finite coloring.
\end{corollary}
\begin{proof}
For fixed $k$ only the universal quantifier remains. For the hardness reduction, enumerate $0,\ldots,k-1$ unconditionally and additionally $k$ exactly if the source machine halts. Corollary~\ref{thm:events} gives a binary automatic graph with chromatic number exactly $k$ on nonhalting and $k+1$ on halting. Finally, given a valid $k$, use the first proper $k$-assignment in each finite length layer. This bounded search is primitive recursive in the tables, $k$ and the input, with a default outside the domain. Adjacent vertices consult the same assignment.

\end{proof}
\paragraph*{Proof of Main Theorem~\ref{thm:summary}.}
Combine Lemmas~\ref{lem:upper}, \ref{thm:bcl} and \ref{thm:fincol} with Corollary~\ref{cor:firststrict}. For strictness, fix a nonhalting machine in Lemma~\ref{thm:bip}: the resulting binary length-preserving graph has $\chi=2$ and $\crg=\infty$ (and $\om=2$, $\operatorname{og}=\infty$ by an edge and bipartiteness). For the second implication take a program of infinite range in Corollary~\ref{thm:events}: its binary length-preserving graph has $\om=2$, $\chi=\crg=\infty$ and odd girth at least $2r+1$. Both are valid automatic simple graphs. The observer enumeration covers rational inputs. Specified tuples have decidable membership by reachability with bounded input positions, so the finite-subgraph upper bound for $\FC$ transfers too. For arity $j>2$ use the map $(x_1,x_2)\mapsto(x_1,x_2,x_1,\ldots,x_1)$ on each of the two relations; this preserves lengths and observed collisions in both directions. We need no rational clique upper bound. \hfill$\square$
\section{Exact chromatic profiles}\label{sec:profiles}
The event-count compiler already produces the required ordinary chromatic numbers. To prescribe regular chromatic numbers as well, we first remove all finite regular witnesses without changing the enumerated range, then impose a finite cap by a marked product. The two steps are independent of the full regular-transfer theorem. The same avoidance lemma also gives a stronger switch-level statement for the original slot construction (Appendix~\ref{app:oldprofiles}).

\paragraph*{Range preservation without regular colorability.}
Fix $r\ge2$. The switch $B_{e,n,w}$ uses the fixed interpreter of Section~\ref{sec:fincol}, with a common tape alphabet and transition table for all literals $e$. Its input and key are compared locally at initialization, and equal-key steps use only that fixed table. The slot scanner also has fixed control, independent of $e,n,w$. Thus one ambient binary length-preserving simple automatic relation $B_r$ admits all literal keys. The regular test requiring literal $e$ in every slot selects a union $U_e$ of whole components inducing $G_{e,r}$; edges preserve key vectors. All edges in the ambient relation are between valid slot words, and the odd-girth argument applies to mixed literals as well. One fixed binary coding suffices.

\begin{lemma}[Range-preserving avoidance]\label{lem:avoid-profile}
For any c.e. predicate $P(e)$ implying finiteness of $W_e$, there is a total computable map $a\mapsto d(a)$ with $W_{d(a)}=W_a$ and $\neg P(d(a))$. In particular one can choose such a map for which $B_r[U_{d(a)}]$ has no finite regular coloring.
\end{lemma}
\begin{proof}
For parameters $(a,b)$, dovetail enumeration of $W_a$ with the search for a certificate of $P(b)$; upon finding one, additionally enumerate all natural numbers. The parameter theorem gives an index function for the partial function returning the $i$-th enumerated value on input $i$ (undefined if it never appears). The parameterized recursion theorem gives a total computable fixed-point map $d(a)$ whose enumeration searches for $P(d(a))$. Success would give $W_{d(a)}=\N$, contradicting the assumed finiteness. Thus the range is exactly $W_a$ and the predicate fails, for every $a$ including indices of infinite range.
For the stated application, take $P(e)$ to mean that $G_{e,r}$ has a finite regular coloring. Enumerating finite output automata and testing same-color edges by synchronous emptiness semidecides $P$, which implies finite range by Corollary~\ref{thm:events}.
\end{proof}

\paragraph*{A marked product with an exact regular cap.}
For each $n\ge1$ and $0\le i<n$ put
\[
 t_{n,i}=0^i1\,0^{n-1-i}1.
\]
The first and second occurrences of $1$ delimit the fields uniquely, and $|t_{n,i}|=n+1$. Define a fixed relation $B^*_r$ on binary words by
\[
 t_{n,i}x\; B^*_r\; t_{m,j}y
 \quad\Longleftrightarrow\quad n=m,\ i\ne j,\ x\,B_r\,y.
\]
This is synchronous: read two marked prefixes of the same length, check that they are distinct, then run the recognizer for $B_r$ on the aligned suffixes. A finite automaton checks that both second delimiters occur simultaneously, with one first delimiter on each track and different positions for those first delimiters. The relation is simple, symmetric and length-preserving. Projection to the suffix is a graph homomorphism, and on each fixed width the induced layer is the categorical product with $K_n$.

For a regular union of components $U$ of $B_r$ and an extended integer $L\ge2$, put
\[
 V(U,L)=\{t_{n,i}x:x\in U,\ 1\le n\le L,\ 0\le i<n\}.
\]
For $L=\infty$ there is no width bound. The prefixes form a regular language, finite at finite $L$, so $V(U,L)$ is effectively regular and is a union of whole components. For each fixed $U$, the finite restrictions increase and exhaust $V(U,\infty)$.

\begin{lemma}[Marked-product cap]\label{lem:marked-cap}
Suppose $H=B_r[U]$ has $\chi(H)=K$, $\crg(H)=\infty$, $\om(H)=2$ and $\operatorname{og}(H)\ge g$. For $2\le K\le L\le\infty$, the restriction of $B^*_r$ to $V(U,L)$ has profile $(2,K,L)$ and odd girth at least $g$.
\end{lemma}
\begin{proof}
Projection preserves the ordinary color upper bound and odd-girth lower bound; cliques project injectively since $H$ has no loops, and width two retains an edge. At each fixed width $n$, Lemma~\ref{lem:complete-product} applies to the distinct equal-length prefixes $t_{n,i}$: the ordinary and regular chromatic numbers are $\min(K,n)$ and $n$, respectively. A regular coloring of the full restriction restricts regularly to any fixed width, and for finite $L$ the marker position gives one regular $L$-coloring across all widths. Thus the regular chromatic number is $L$; for $L=\infty$ the width bounds are unbounded. The ordinary chromatic number is $K$, by projection and widths $n>q$ for every finite budget $q<K$ (allowed since $K\le L$). If $K=\infty$, then $L=\infty$ and $\min(K,n)=n$; arbitrarily large widths exclude every finite budget.
\end{proof}

\begin{proof}[Proof of Main Theorem~\ref{cor:jointprofiles}]
Fix $r\ge2$ with $2r+1\ge g$. For every finite $K\ge2$, choose effectively an index $a_K$ of range size $K$; for $K=\infty$, choose an index of infinite range. Put $U=U_{d(a_K)}$. Corollary~\ref{thm:events} and Lemma~\ref{lem:avoid-profile} give the hypotheses of Lemma~\ref{lem:marked-cap}. Use the single ambient relation $B^*_r$ and the domain $V_{K,L}=V(U,L)$. The domain tests, component property and increasing exhaustion were established above. Explicitly, for fixed $g$, represent each extended integer by a tag distinguishing a finite integer (given in binary) from $\infty$. Compute $a_K$, then $d(a_K)$; construct a DFA for the literal-key restriction and concatenate it with the regular marker language for $L$. Thus the promised effective domain is a DFA constructed from $(K,L)$, without computing the optimal coloring of an arbitrary input graph. In particular, if $K=\infty$ then $L=\infty$ and neither coloring has a finite budget. This proves all assertions.
\end{proof}

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.48cm,y=.40cm,font=\scriptsize]
\foreach \i/\a in {0/2,1/3,2/4,3/5,4/\infty}{
 \node at (\i,-.7) {$\a$}; \node at (-.7,\i) {$\a$};
 \foreach \j in {0,...,4}{\ifnum\j<\i\draw[gray!55] (\i-.42,\j-.42) rectangle (\i+.42,\j+.42);\else\filldraw[fill=blue!13,draw=blue!45] (\i-.42,\j-.42) rectangle (\i+.42,\j+.42);\fill[blue!65!black] (\i,\j) circle (1.15pt);\fi}}
\node at (2,-1.33) {ordinary $K$};
\node[rotate=90] at (-1.4,2) {regular $L$};
\node[anchor=west,align=left,font=\small] at (5.15,2) {$2\le K\le L\le\infty$\\ $\om=2$, $\operatorname{og}\ge g$\\ one ambient relation for each $g$};
\end{tikzpicture}
\caption{Joint profiles from Main Theorem~\ref{cor:jointprofiles}. The displayed grid samples the allowed extended integers; every pair satisfying the inequality is attained.}\label{fig:profiles}
\end{figure}

\section{Algebraic restrictions on finite observations}\label{sec:obsalgebra}\label{app:algebra}
The preceding sections use unrestricted finite-state observers to explain the gap between ordinary and regular colorability. We now vary the observer class itself while keeping the same conflict criterion. The resulting decision problems for rational relations are as follows.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Allowed finite observers & Separation \\
\midrule
Commutative monoids & Decidable \\
Commutative monoids with prescribed units & Decidable \\
Abelian groups & Decidable \\
Groups & c.e., undecidable \\
All monoids ($r\ge2$) & $\Sigma^0_1$-complete \\
\bottomrule
\end{tabular}
\end{center}
Commutativity reduces words to counter vectors and leads to an effective lattice test. In contrast, finite groups already encode an undecidable finite-quotient problem, even when the underlying graph has a fixed regular two-coloring. We present the explicit paired-conflict formulation, prescribed-unit test and restricted graph reduction alongside the known separability and finite-quotient results; no priority assertion is made for the general algebraic boundary.
\begin{mainthm}[Algebraic boundary of observation]\label{thm:algebra}
\begin{enumerate}
\item For rational inputs, separation by finite commutative observers is decidable. More generally, the input may be a finite list of linear sets specifying the exact semilinear image of the paired Parikh vectors of tuple conflicts. Any specified subset of letters may be required to act by units; the extremes give commutative monoids and finite abelian groups.
\item For finite groups, separation on rational inputs is computably enumerable but undecidable already for diagonal separation on length-preserving simple automatic graphs on $\{0,1\}^*$. The reduction tests survival of a word in a finite quotient of a finitely presented group. The first bit gives a regular two-coloring, with zero on the empty word.
\end{enumerate}
\end{mainthm}
The input here specifies paired conflicts, and the criterion forbids equality of their images under one shared observer. The commutative algorithm returns yes precisely when there is one permitted finite observer distinguishing every conflict; in particular no effectiveness is claimed for an unspecified conflict set. We prove both parts below.

\subsection{Commutative observations with prescribed units}
Recognizable separation of semilinear sets has established decision procedures \cite{ChoffrutGrigorieff,CollinsKZ}. Here the input describes paired conflicts under one shared morphism, with specified unit letters. We restrict unary observers rather than edge recognizers \cite{MorvanAlgebras}.

The choice of units matters even for equal-length words. Separate $\{(a^n,b^n):n>0\}$ from equality on $\{a,b\}^*$. If either letter is unrestricted, its presence bit suffices. If both must be units, a common multiple of their orders forces a collision.

Let $U\subseteq\Sigma$ specify the letters whose images must be invertible. Write $\Psi$ for the Parikh map. For arity $r$, concatenate the $r$ Parikh vectors to obtain $d=r|\Sigma|$ counters. Call coordinates belonging to $U$ modular. Let $Z\subseteq\N^{2d}$ be the paired vectors of a set of conflicts between $r$-tuples. We seek one observer distinguishing the endpoints of every conflict under coordinatewise application. Separation uses all pairs from $A\times B$, giving $Z=X\times Y$ for their respective images $X,Y$. Graph coloring uses the edges directly ($r=1$). The images are effectively semilinear for rational relations: take the Parikh image of the regular language of accepting transition sequences and sum the contributions of each transition on each tape. We give the test directly to include mixed choices of $U$; compare semilinear recognizable separation \cite{CollinsKZ}.

For integers $t\ge0,m\ge1$, compare modular coordinates modulo $m$. On each remaining coordinate identify equal counts, and also counts both at least $t$ and congruent modulo $m$. Denote the product equivalence by $\equiv_{t,m}$. Each test comes from a finite commutative observer: take the product over letters of the corresponding additive quotients of $\N$, reusing this observer on each tape. Conversely, powers of any element of a finite monoid are eventually periodic, from exponent zero for units. A common threshold and common multiple of the periods therefore give a test refining any permitted observation, by commutativity. Hence the observer fails to exist exactly when $Z$ contains an equivalent pair for every test. The sequence $(t,m)=(s,s!)$, $s\ge1$, is cofinal under refinement.

\begin{proposition}[Mixed counter obstruction]\label{prop:commobs}
Write $Z$ as a finite union of linear sets
\[
 (a,b)+\sum_{i=1}^l\N(u_i,v_i).
\]
No such observer exists iff some component admits a set $J\subseteq[l]$ and nonnegative integers $c_i$ for $i\notin J$ such that, putting
$(a',b')=(a,b)+\sum_{i\notin J}c_i(u_i,v_i)$, both conditions hold:
\begin{enumerate}
\item In every nonmodular coordinate, the periods in $J$ grow on both sides or neither. In the latter case the two residual entries agree. Growth means a positive entry in at least one selected period on that side.
\item $a'-b'\in\sum_{i\in J}\mathbb Z(u_i-v_i)$.
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Necessity: extract stable and diverging periods.} Choose witnesses to failure along the cofinal tests. Pass to a subsequence in one component, then successively to subsequences on which each coefficient is constant or tends to infinity. Let $J$ index the latter. If either nonmodular entry is bounded, it is eventually below threshold, forcing exact equality; hence both are bounded and the residual entries agree. Otherwise both grow. On modular and growing coordinates the witnesses give congruence modulo $s!$; on the remaining coordinates exact equality gives the same congruence. Put $L_0=\sum_{i\in J}\mathbb Z(u_i-v_i)$. Thus $a'-b'\in L_0+s!\mathbb Z^d$ along the unbounded subsequence. In $\mathbb Z^d/L_0$, Smith normal form gives a finite sum of cyclic groups and free copies of $\mathbb Z$. Every nonzero class survives some finite quotient (reduce a nonzero free coordinate modulo a suitable integer, or project onto a nonzero torsion coordinate). The exponent of this quotient divides all sufficiently late factorials, which contradicts the congruences for a nonzero residual class. In particular $\bigcap_{m\ge1}(L_0+m\mathbb Z^d)=L_0$, so actual membership follows.

\emph{Sufficiency and decision.} Write $b'-a'=\sum_{i\in J}z_i(u_i-v_i)$. For a requested test take each selected coefficient congruent to $z_i$ modulo $m$ and large enough for every growing entry to reach $t$. All residues agree, and the stationary nonmodular entries agree exactly. This includes $J=\varnothing$. Enumerate $J$ and decide the remaining linear integer constraints by Presburger arithmetic. In positive instances one can find a separating test by enumeration.
\end{proof}

For $U=\Sigma$, form the difference set $\{x-y:(x,y)\in Z\}=\bigcup_j(b_j+\sum_i\N p_{ji})$. Proposition~\ref{prop:commobs} gives separation iff $b_j\notin\sum_i\mathbb Zp_{ji}$ for every $j$: residual lattice membership implies full lattice membership, and conversely select all periods as $J$. For a graph against equality this simplifies to the difference set $\{\Psi(x)-\Psi(y):(x,y)\in E\}$, since a diagonal collision is exactly equality of the two images. Only this difference image is needed in the abelian graph case.

Appendix~\ref{app:unitexamples} illustrates why mixed growth and the specified unit set matter.

\subsection{Finite groups}\label{thm:groupobs}
The problem concerns related endpoints, not separation of two regular languages by a group language, which is decidable \cite{PlaceZeitoun}. The external undecidability input is Bridson--Wilton \cite[Theorem~A]{BridsonWilton}: deciding existence of a proper finite-index subgroup from a finite group presentation is impossible in general. Such a subgroup yields a nontrivial finite permutation image by the action on its cosets (the kernel is its normal core); conversely, the kernel of a surjection onto a nontrivial finite group is a proper finite-index subgroup. Hence the input theorem applies exactly to the nontrivial-finite-quotient problem used below; it requires neither a word-problem algorithm nor residual finiteness of the input group. The rest of the reduction uses the explicit graph construction and invertible binary coding.

We reduce survival of a nonempty word $u$ in a finite quotient of a finite presentation $\Gamma=\langle A\mid R\rangle$ to the diagonal instance of Main Theorem~\ref{thm:algebra}. The quotient criterion allows us to work solely with group morphisms separating edge endpoints.

\begin{proof}[Proof of the finite-group assertion]
\emph{Encode the presentation.} Use the alphabet $\Sigma=A\sqcup\bar A\sqcup\{z\}$, where formal inverses are distinct letters and $z$ is fresh. Regard relators as words in $A\sqcup\bar A$. Let $C$ be the finite set of equal-length word pairs consisting of all $(b,b)$ for $b\in\Sigma$, all $(bz,zb)$ for $b\ne z$, all $(a\bar a,zz)$ for $a\in A$, and $(r,z^{|r|})$ for every $r\in R$. On $\Sigma^*$ take the symmetric closure of the relation
\[
 E_0=\{(u,z^{|u|})\}\,C^*,
\]
where multiplication is coordinatewise concatenation and $u\in(A\sqcup\bar A)^+$ is fixed. Every pair is $(u\alpha,z^{|u|}\beta)$ for $(\alpha,\beta)\in C^*$. The first word begins with a non-$z$ letter and the second with $z$, regardless of the suffixes. Thus neither the empty word nor $z$ is an admissible choice of $u$; no diagonal edge occurs. The convolution is regular and all pairs are equal-length. Symmetric closure preserves these facts, and the first-letter test gives a regular two-coloring (the empty word is isolated).

\emph{Extract a quotient from an observer.} Let $h:\Sigma^*\to H$ be a morphism to a finite group, replacing $H$ by its image, which is a subgroup. Let $T\le H\times H$ be generated by the images of $C$; since the group is finite, the positive monoid of these images is exactly $T$. It contains $\Delta_H$ by the diagonal generators. Set $N=\{a\in H:(a,1)\in T\}$. Conjugation by diagonal elements shows $N\trianglelefteq H$, and multiplying by a diagonal element shows $(a,b)\in T$ iff $ab^{-1}\in N$. Put $v=(h(u),h(z)^{|u|})$. A collision on $E_0$ exists iff $vT$ meets $\Delta_H$, equivalently $v\in T$. Thus absence of collisions is equivalent to unequal images of $h(u)$ and $h(z)^{|u|}$ in $H/N$.

Write $\widetilde h$ for the composite into $H/N$. All pairs of $C$ agree under this quotient. In particular $\widetilde h(z)$ is central; the normalized images $\widetilde h(a)\widetilde h(z)^{-1}$ and $\widetilde h(\bar a)\widetilde h(z)^{-1}$ are mutual inverses. The normalized image of every relator is the identity by its defining pair in $C$. They therefore define a homomorphism from $\Gamma$ to the finite group $H/N$. The image of $u$ is nontrivial precisely when $v\notin T$. Taking the image of this homomorphism gives the required finite quotient if the graph has a valid group observation.

\emph{Build an observer from a quotient.} From a finite quotient distinguishing $u$, map $a,\bar a$ to their mutually inverse images and $z$ to the identity. The images of every pair of $C$ coincide, so $T$ is diagonal and $v$ is not in $T$. This yields a valid observation by a finite group and proves the equivalence.

For the upper bound, enumerate finite group tables and letter images and test collisions by automaton emptiness.
For undecidability, given $\Gamma=\langle a_1,\ldots,a_d\mid R\rangle$, a nontrivial finite quotient exists iff some generator $a_i$ survives in a finite quotient: if every generator maps to the identity then so does the whole group. Construct the graph above for each one-letter word $u=a_i$, and apply a hypothetical decision procedure for the promised diagonal separation instances to all these graphs, after the binary coding below. Accept iff at least one answer is yes. When $d=0$ return no. This finite-query computable reduction decides the nontrivial-finite-quotient problem, contrary to Bridson and Wilton \cite{BridsonWilton}. The empty word is not a survival witness; no reduction call uses it. We use a finite-query reduction here, not an assertion of many-one completeness.

\emph{A binary code preserving group observations.}
Order the $d$ letters with $z$ first, indexing from zero. Encode letter $i$ by $0^i10^{d-1-i}$. Every binary group morphism pulls back along this code. For the converse let $h$ be a separating morphism to a finite group $H$. Use the group of permutations of $\mathbb Z_d\times H$, acting on the right. Bit zero increments the phase. Bit one first multiplies the second coordinate on the right by the image under $h$ of the current phase's letter, then increments the phase. Both operations are invertible. From $(0,1_H)$ a coded word $w$ ends at $(0,h(w))$. Thus the induced permutations separate the encoded edges. The argument works for any finite alphabet with this code. In the reduction the two first bits differ since $u$ starts with a non-$z$ letter. Add every noncode as an isolated vertex. This gives the fixed domain $\{0,1\}^*$ with the same first-bit coloring for every instance, assigning zero to the empty word.
\end{proof}

Both orders of diagonal separation have the same qualitative boundary by the common quotient criterion. Appendix~\ref{app:unitexamples} records the corresponding numerical observation formula and compact-space interpretation.

\section{Logical and quantitative consequences}\label{sec:communication}
The classification has consequences for logic, language separation and finite obstruction sizes.

\subsection{A logical expressibility consequence}
The distinction between arbitrarily large finite cliques and an infinite clique is fundamental. The nonhalting graph of Lemma~\ref{thm:bcl} has finite cliques of every size but no infinite clique, because every connected component is finite. More generally, first-order logic with Ramsey quantifiers admits effective model checking on word-automatic structures \cite{BGLZ}. In the graph signature (one binary edge relation and equality, with variables ranging over the vertex domain), suppose a fixed sentence of that logic defined any of bounded finite clique size, ordinary finite colorability, regular finite colorability, or their complements. Running its effective model-checking algorithm on each automatic graph description would decide that property, contradicting Main Theorem~\ref{thm:summary}. This already holds on the binary length-preserving subclass. The argument is a consequence of the classification, not a new hardness construction.

\paragraph*{Two language-theoretic consequences.}
By \cite[Proposition 22, p.~21]{LW}, disjoint automatic relations $R_1,R_2$ effectively yield regular synchronization languages $S,T$ of finite shiftlag such that a recognizable separator exists iff some regular $U\subseteq T$ represents the same relation as $S$ (via the two tape projections). Here finite shiftlag means a uniform bound on the length of consecutive tape switches occurring at lag greater than that length (lag is the absolute prefix-length imbalance; see \cite[p.~5]{LW}). Our diagonal hard instances are disjoint, so the earlier reduction implies that the latter problem is $\Sigma^0_1$-hard. We claim hardness only, not completeness for general resynchronized definability.

Regular separability of disjoint visibly pushdown languages is $\Sigma^0_1$-complete even on balanced single-turn inputs over two call and two return symbols. The reduction uses reversed first words as calls and second words as returns. Appendix~\ref{app:language} gives the two-way separator translation; the general undecidability was known \cite{Kopczynski}.

\paragraph*{Further consequences.} For fixed $k\ge2$, finite non-$k$-colorable witnesses have no total computable bound, even as a function of the entire graph description, on their vertex count or maximum word length, even on binary length-preserving graphs with chromatic number $k$ or $k+1$ (Appendix~\ref{app:obstruction}). The connected locally finite variants (Appendix~\ref{sec:connected}) and compact-space and message-capacity results (Appendix~\ref{app:observations}) are supplementary.
\section{Conclusion}
A clique bound, an ordinary coloring and a regular coloring are finite witnesses of different kinds. The classification separates their decision complexities, and the exact joint profiles show how far apart their numerical costs can be, even in one automatic relation with clique number two and prescribed odd girth. Restricting the observation monoid changes decidability again. Together these results distinguish abstract finite witnesses from those that must be realized by finite-state observations.
\section*{Preprint status and disclosure of generative AI use}
Version 4.3 (19 December 2026) clarifies the numbering, finite-budget and effectiveness conventions, the external theorem used for group observations, and the interfaces of the supplementary palette transfer. The main theorem statements and their mathematical arguments are unchanged from version 4.2. This manuscript has not undergone independent expert peer review.
ChatGPT was used substantively in generating and developing mathematical ideas, proofs, manuscript text, verification code and Lean formalization. The author takes responsibility for reviewing the arguments and for the submitted work.

\paragraph*{Formalization status.} V33-N11 is a separate Lean development. It uses Lean 4.19.0 and Mathlib v4.19.0 and reports kernel replay of 234 modules, including the core synchronous classification, asynchronous classification in a tagged binary encoding, the full joint-profile conclusion by the independent marked-product proof (\texttt{V32.mainII}), effective semilinear images and mixed commutative decision procedures, and finite observation resource formulas. Section~\ref{sec:profiles} presents the mathematical route of that joint-profile proof; the stronger switch-level claims in Appendix~\ref{app:oldprofiles} are not certified in full. The finite-group reduction is verified conditional on the external source undecidability theorem of Bridson and Wilton, not formalized there. Some input encodings, combined promises, general transfer interfaces and supplementary consequences remain unverified. A theorem-to-declaration map in the separate replication archive records the encoded statements, premises and gaps. The project reports no \texttt{sorry}, \texttt{admit} or project axioms. Its source, check script and transitive axiom audit are retained separately and are not included in this TeX-only submission. N11 was not independently rebuilt for this revision, and equivalence of every manuscript construction to its numerical Lean implementation is not claimed. The consolidated template-extraction, palette-threshold, quotient-reconstruction, avoidance and common history arguments have not been independently formalized as stated here.

\appendix
\section{General palette transfer}\label{sec:transfer}
We extend the ordinary palette threshold of Section~\ref{sec:fincol} to regular observations and arbitrary tuple families at threshold two. Use the same bases, palettes, allowed tuples, slots and tail $S_{>k}$. A labeled slot encodes a base vertex (with key) and a palette vertex; a layer word is their concatenation in tuple order. A template map $F\to L_\lambda$ preserves adjacency. Insertion or erasure preserves regular inverse images if the preimage of every regular language under the indicated slot map is regular on its input domain. B and C are sufficient alternatives, not mutually exclusive or exhaustive; D uses a different tail.

\paragraph*{Interface conventions for the transfer argument.}
For clarity, the layer convention is the full product of Section~\ref{sec:fincol}: for each admitted tuple $(\lambda_1,\ldots,\lambda_m)\in\mathcal W$, every choice of base vertices and palette labels occurs. Two layer words are adjacent precisely when they have the same key tuple, all corresponding palette labels are adjacent, and the base tuples satisfy the odd-coordinate edge test (unchanged coordinates are equal). Distinct layers are disjoint. Base codes include their key; the regular coding assumptions refer to these keyed word domains, not to an unkeyed projection. An insertion is the map from a base code to its valid labeled slot, with label fixed by the relevant template vertex or by the selector in D. The corresponding erasure maps a labeled slot to its base code. Whenever a regular inverse-image hypothesis is used, it means that for every regular language in the target word space its preimage, relative to the map's source domain, is regular. No algorithm for arbitrary such maps is implicit.

Here is how these interfaces justify the lifting used below. In B two representatives of one common quotient type have the same recorded transition morphism values at each template label, even when their keys differ. Choose actual within-key edge witnesses for each requested quotient edge and the same representative at unchanged positions. A finite set $J$ of keys suffices for these choices; $J^m\subseteq\mathcal W$ then admits every resulting key tuple, and the full layer gives the required edge. In C the type equality is only used within one key, so the witnesses occupy repeated positions of that key in the admitted tuple, while every other base position is fixed. The same template for that tuple supplies both sets of labels. These are the representative-independence and coordinatewise edge-lifting requirements of the amplification test; they are justified by the stated B or C hypotheses, not postulated for arbitrary encodings. For D only keys in all-large admitted tuples contribute to the active tail; a selected label has an odd closed walk in its component, and two labels in that component have an odd walk between them (use a detour through an odd cycle if necessary).

The equivalences in this appendix describe existence of ordinary or regular colorings under their respective hypotheses. For example, the finite context transformation set in D need not have been computed, and the finite type map in C is existential for each observer. Effective construction is asserted only where effective descriptions and the necessary operations are supplied. The appendix is supplementary: Main Theorem~\ref{thm:summary} uses the ordinary threshold, and Main Theorem~\ref{cor:jointprofiles} uses its independent marked-product argument, not the general regular-transfer branches.
\begin{center}
\begin{tabular}{@{}p{.24\linewidth}p{.69\linewidth}@{}}
\toprule
Branch & Additional requirement and tail to test \\
\midrule
Ordinary, $k\ge2$ & Arbitrarily many occurrences of each large key with a template within each witnessing tuple, of order bounded per key; all large keys. \\
Regular: common & Ordinary occurrence condition, basic coding conditions, one insertable template and arbitrarily large $m$ with $J^m\subseteq\mathcal W$ for each finite nonempty large-key set $J$; all large keys. \\
Regular: keywise & Ordinary occurrence condition, basic coding conditions, automatic key/edge tests and uniform finite types within keys; all large keys. \\
Arbitrary family, $k=2$ & Only keys in all-large tuples; no occurrence requirement. Regular case also needs basic coding conditions and label insertion preserving regular inverse images, selecting a fixed nonbipartite component per key. \\
\bottomrule
\end{tabular}
\end{center}

\begin{theorem}[Exact palette transfer]\label{thm:obsevent}
\textbf{A. Ordinary transfer.} Under the occurrence condition of Lemma~\ref{lem:palette-threshold},
\[
 \chi(\mathcal P(B))\le k\iff\chi(S_{>k})\le2.
\]
\textbf{B--C. Regular transfer.} Retain the occurrence condition above. For regular coloring assume injective regular slot codes for base and labeled slots, a regular uniquely parsed domain of nonempty labeled concatenations, and regular large-slot tests. Small palettes must have a joint regular $k$-color assignment independent of the base vertex. On large slots assume label erasure preserves regular languages under inverse image. Then
\[
 \crg(\mathcal P(B))\le k\iff\crg(S_{>k})\le2
\]
under \emph{either} of the following additional conditions.
\begin{enumerate}
\item \emph{B. Common template.} For each finite nonempty set $J$ of large keys there are arbitrarily large integers $m$ with $J^m\subseteq\mathcal W$. There is a finite graph $F$ with $\chi(F)>k$ and homomorphisms $h_\lambda:F\to L_\lambda$ on large keys. For each $j\in V(F)$, inserting $h_\lambda(j)$ into a base slot preserves regular languages under inverse image.
\item \emph{C. Keywise observation.} On large base slots, equality of keys and base adjacency are automatic. For every finite monoid morphism $\alpha$ on labeled words, there is a finite regular type map $\tau$ on large base slots such that, within each key,
\[
 \tau(u)=\tau(v)\ \Longrightarrow\
 \alpha(\operatorname{code}(u,l))=\alpha(\operatorname{code}(v,l))
 \quad\text{for every palette vertex }l .
\]
No single template across keys is needed.
\end{enumerate}
\textbf{D. Arbitrary families at threshold two.} At $k=2$ the ordinary equivalence holds for \emph{any} tuple family on replacing the tail by the disjoint union of the bases of keys occurring in all-large tuples. For the regular equivalence on this same tail, retain the basic coding, testing, small-color and erasure assumptions and replace both alternatives and the occurrence hypothesis by one condition. Select a label at each large base vertex in a fixed nonbipartite component per key, with selected insertion preserving regular languages under inverse image.
\end{theorem}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\node[draw,rounded corners=2pt,align=center,text width=2.5cm,minimum height=1.0cm] (h) at (0,0) {$H$: base or quotient\\test loops first};
\node[draw,rounded corners=2pt,align=center,text width=2.7cm,minimum height=1.0cm] (p) at (3.6,0) {$P_m(H)$\\vary admitted slots};
\node[draw,rounded corners=2pt,align=center,text width=3.0cm,minimum height=1.0cm] (t) at (7.6,0) {$T_F=K_k^F$\\$|V(T_F)|=k^{|V(F)|}$};
\draw[->,thick] (h)--(p);\draw[->,thick] (p)--(t);
\node[align=center,anchor=north,font=\scriptsize] at (3.6,-.6) {insert each template label $j$\\lift changes inside an admitted layer};
\node[align=center,anchor=north,font=\scriptsize] at (7.6,-.6) {$x\mapsto v(x)=(c(x[j]))_{j\in V(F)}$\\$\chi(F)>k$ excludes loops};
\node[align=center] at (3.8,-1.85) {Uniformly bounded templates at unbounded arities $\Longrightarrow H$ bipartite};
\end{tikzpicture}
\caption{The common extraction in the general transfer theorem. For quotient types, representative independence and coordinatewise edge lifting are required before the homomorphism is defined; a quotient loop already contradicts the loop-free target. The separate arbitrary-family two-color argument does not require this amplification.}\label{fig:transfer}
\end{figure}

\begin{proof}
\emph{A and sufficiency in B--D.} Lemma~\ref{lem:palette-threshold} proves A. Its small-palette/parity rule also proves the other sufficiency directions (for D use the active tail). In the regular case guess the unique cuts and perform these tests with finite memory.

\emph{Common extraction in B--C.} Apply the amplification test following Lemma~\ref{lem:complete-product} to the observation quotients below. Figure~\ref{fig:transfer} depicts this test; only representative independence and the stipulated lifts remain to be checked.

\emph{B. Regular necessity: one common quotient.} Take $\alpha$ to be the transition morphism of a regular $k$-coloring. Give $u$ the tuple of values of $\alpha$ after the specified insertions. Its fibers are regular. Form the finite quotient $H$ of the tail by these types, retaining loops. If the tail is empty we are done. Choose one base representative per type and one actual edge per quotient edge (including loops). Let $J$ be the finite set of their keys. At each admitted common arity $m$ with $J^m\subseteq\mathcal W$, define the vector on a tuple of types by composing their recorded transformations, separately for each $j\in V(F)$, and reading the final colors. To lift any indicated change, use its edge witness; for unchanged positions use the same representative. Both resulting words have the same key tuple in $J^m$. This gives the required lifting, including loops. Thus $H$ is bipartite; pull back its two-coloring.

\emph{C. Regular necessity: keywise quotients.} Form $H_\lambda$ by $\tau$ within each large key. In each witnessing tuple fix the other base positions. At the repeated positions the type property makes every transformation used by the vector independent of representatives, even when the template varies. Any indicated change lifts to an edge within the key; unchanged positions use identical representatives. The common extraction step again applies, with $|V(F)|\le b_\lambda$, and proves bipartiteness of each $H_\lambda$. To make the pullback uniform, record the subset of types present at a key and the pairs joined there. Each bit is regular on base slots: existentially project witnesses at the same key using the automatic tests and regular type fibers. There are only finitely many resulting graphs. Use a fixed two-coloring for each, evaluated at the type of the input. This gives a single regular coloring.

\emph{D. Threshold two: ordinary coloring.} Call the keys occurring in all-large tuples active. If an active base has an odd cycle, vary just that coordinate along the cycle in a witnessing tuple, keeping the other base coordinates fixed. Simultaneously traverse odd cycles in all palettes to a common odd multiple of the lengths. This odd closed walk rules out two colors.

\emph{D. Threshold two: regular coloring.} Let $\alpha$ track both the domain and the coloring. Write $s(u)$ for the selected labeled slot. Let $D$ be the finite set of transformations of concatenations of selected large slots, including the empty word. For a large base vertex $u$, list the pairs $p,q\in D$ for which $p\alpha(s(u))q$ accepts the domain. This is a regular finite-valued test by the insertion hypothesis. Only existence of the finite set $D$ is used. The list is nonempty exactly on active keys and constant within each key, since each layer includes all base vertices and labels. Read the color for the first pair in a fixed order. This also proves regularity of the active domain.

For adjacent $u,v$ of an active key use identical selected contexts realizing that pair. Between the two middle labels there is an odd walk, and at every context label there is an odd closed walk, by the component condition. Extend to a common odd length by backtracking. Alternate $u,v$ at the middle slot and leave the remaining base vertices fixed. Each step is an edge, so the two extracted colors differ. This proves the last assertion.
\end{proof}

\paragraph*{Scope of the alternatives.}
Rational insertion and erasure suffice for the inverse-image conditions by projection. Complete palettes use $F=K_{k+1}$ with the first $k+1$ labels. Branch C applies, for instance, if a labeled slot concatenates a field determined solely by the key and label with a base field extracted regularly from the base code. Its type is the transformation of that base field. More explicitly, take keys odd $n\ge3$, base $K_2$ and palette $C_n$. Use $1^n$ followed by a delimiter and base bit, marking one unary position on an extra track for the label. At $k=2$ branch C applies to all concatenations. No finite common template of chromatic number greater than two can map to all these cycles: its shortest odd cycle would map to an odd closed walk in arbitrarily long odd cycles.

For $k>2$ the occurrence hypothesis cannot simply be dropped. At arity one, $C_5\times K_4$ is three-colorable by projection although its $k=3$ tail is not bipartite.

\subsection{Complete-palette profiles and switch-level consequences}\label{app:oldprofiles}
For the original slot construction, fix a literal $e$ and $r\ge2$, and optionally impose an upper bound $p$ on the palette sizes, with $p=\infty$ denoting no restriction. Denote the resulting graph by $G^{\le p}_{e,r}$. Its admissible tuples are all nonempty tuples of the retained keys. For $k\ge2$ write $S=\bigsqcup_{k<n\le p,w}B_{e,n,w}$.
\begin{lemma}[Complete-palette regular transfer]\label{lem:complete-regular}
For $k\ge2$, $\crg(G^{\le p}_{e,r})\le k$ if and only if $S$ admits a regular two-coloring.
\end{lemma}
\begin{proof}
Apply the common-template branch of Theorem~\ref{thm:obsevent}. All nonempty tuples of retained keys are admitted, so the occurrence and common-arity conditions hold. Use $F=K_{k+1}$, inserting its labels as the first $k+1$ labels of each large palette; this supplies both the uniform order bound and the fixed template homomorphisms. The regular parsing, large-slot tests, fixed-label insertion and erasure were verified in Section~\ref{sec:fincol}. Each small palette uses its own label as a regular color in $[k]$, independently of the base vertex. Hence the regular equivalence applies, including the empty-tail case.
\end{proof}

\paragraph*{Color profiles.}
Since $G_{e,r}$ has an edge, Lemma~\ref{lem:complete-regular} completes its profile:
$\crg(G_{e,r})=\min\{k\ge2:\crg(\bigsqcup_{n>k,w}B_{e,n,w})\le2\}$, with empty minimum infinity.

Equivalently, on that tail of configurations seek a regular set containing every accepting configuration, excluding every start and invariant along each retained step. Indeed, endpoints of a subdivided step have the same color. Normalize by the start color for each key (automatic by uniqueness and projection). Conversely take the membership bit, assigning each midpoint the opposite bit to its source. Ordinary bipartiteness alone does not ensure this regular invariant.

\paragraph*{Switch-level separation.}
The stage map of Lemma~\ref{lem:switch} is a regular homomorphism of the union of all switches to $C_{2r+1}$, whose proper three-coloring composes with that map to give a common regular three-coloring. Write $S_{e,n}=\bigsqcup_w B_{e,n,w}$ (with $r$ fixed). Each such union contains an edge, by taking sufficient width for a compulsory step. Its ordinary chromatic number is three if $n\le |W_e|$ and two otherwise.

\begin{proposition}[Range-preserving separation]\label{prop:range-obstruction}
For fixed $r\ge2$ there is a total computable transformation $a\mapsto e(a)$ of program indices such that $W_{e(a)}=W_a$ and
\[
 \crg(S_{e(a),n})=3\qquad(n\ge1).
\]
In particular $\crg(G_{e(a),r})=\infty$, even when $W_a$ is finite, and $\chi(G_{e(a),r})=\max(2,|W_a|)$.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:avoid-profile} to the predicate $P(e)$ asserting that some $S_{e,n}$ admits a regular two-coloring. It is c.e.: enumerate $n$ and two-output DFAs, testing absence of a same-color edge by synchronous emptiness. If $W_e$ is infinite, every $S_{e,n}$ contains an odd cycle by Lemma~\ref{lem:switch}; hence $P(e)$ implies finite range. Avoidance gives the required index $e(a)$; the common regular three-coloring forces equality. Every tail contains some $S_{e(a),n}$, so Lemma~\ref{lem:complete-regular} rules out finite regular colorability. Corollary~\ref{thm:events} gives the ordinary number.
\end{proof}

The original slots also realize the exact joint profiles in the fixed relation $B_r$ of Section~\ref{sec:profiles}: take $W_a$ of size $K$, restrict to literal $e(a)$ and palettes of size at most $L$. For finite $K\le L$ the event-count upper bound and size-$K$ repetitions (or an edge for $K=2$) give ordinary number $K$; the regular number is $L$: for finite $L$ the first label gives the upper bound, an edge handles $L=2$, and Lemma~\ref{lem:complete-regular} with the switch-level equality excludes every budget $2\le k<L$. For $K=L=\infty$ use infinite range and no cutoff. The key tests preserve components and the finite restrictions exhaust the domain. Clique and odd-girth bounds are unchanged.

\section{Exact rectangle and observation resources}\label{app:resource}
\subsection{Separation and message alphabets}
The central binomial capacity uses the classical antichain mechanism familiar from directed cut covers \cite{AlonCuts}. The shared-machine restriction below adds a finite-state resource budget.

The two directions of diagonal separation have different optimal rectangle counts. The central binomial threshold is the antichain capacity underlying classical directed cut covers (see, e.g., \cite{AlonCuts}); here the codes must have regular fibers, and the next subsection also restricts their shared observer. Write $\rho(A,B)$ for the least number of regular rectangles in a separator containing $A$ and disjoint from $B$, with value $+\infty$ if none exists. Allow the empty union. Let $\Id_V$ denote equality restricted to $V$.

\begin{proposition}[Exact rectangle thresholds]\label{prop:rect}
For any simple undirected graph with nonempty regular domain and $m\ge0$,
\[
\begin{aligned}
 \rho(\Id_V,E)&=\crg(G),\\
 \rho(E,\Id_V)\le m
 &\quad\Longleftrightarrow\quad
 \crg(G)\le \binom{m}{\lfloor m/2\rfloor}.
\end{aligned}
\]
The formulas remain true with equality on the full word domain. The edge relation need not be automatic for these identities.
\end{proposition}
\label{lem:sep}
\begin{proof}
Restrict each side of each rectangle to $V$. A rectangle $A_i\times B_i$ avoiding $E$ contributes an independent regular set $A_i\cap B_i$. If the rectangles cover equality, the intersections cover $V$. Assign each vertex the first set containing it to obtain a regular coloring. Conversely, use one square per color.

In the other order $A_i\cap B_i=\varnothing$. Replacing $B_i$ by $V\setminus A_i$ keeps the separation. Hence the code $S_x=\{i:x\in A_i\}\subseteq[m]$ must satisfy $S_x\not\subseteq S_y$ on every ordered edge. Symmetry makes adjacent codes incomparable. Conversely, such codes with regular fibers give a separator, using the indicated complementary sides.

For completeness, partition the subsets of $[m]$ into inclusion chains with successive sizes $r,r+1,\ldots,m-r$. At $m=0$ there is one chain. When adding a new element, retain an old chain and append its largest member augmented with the new element. Form a second chain from the augmented copies of all members except the largest, omitting it if empty. This partitions the enlarged lattice into chains of the required form. Each chain contains exactly one middle-layer member. Coloring by chains thus gives at most $\binom{m}{\lfloor m/2\rfloor}$ regular colors. In the reverse direction assign distinct middle-layer codes to colors. Finally, for equality on the full domain, add every nonvertex to an existing color in the first construction, and leave the rectangles supported on $V^2$ in the second.
\end{proof}

For the promise that $(x,y)$ is either equal or adjacent, a one-way message from $x$ to the receiver of $y$ succeeds exactly when it colors $G$: equal messages on an edge confuse $(x,y)$ with $(y,y)$. Thus unrestricted and regular message alphabets have respective minima $\chi(G)$ and $\crg(G)$; fixed-length bit costs are their ceiling base-two logarithms when finite. A regular message is effectively computable. An ordinary finite coloring need not be computable in general, but on length-preserving graphs it can be made computable given a finite color bound (Corollary~\ref{cor:fixedordinary}). For empty domains the promise is vacuous. The rectangle thresholds are for nonempty domains.
\subsection{Finite verification and the order of quantifiers}\label{sec:obsquotient-full}
\paragraph*{Uniform quotient reconstruction.}
For a domain automaton with $N_V$ states and a canonical, domain-checking edge automaton with $N_E$ states, every realized state of $D$ has a representative of length at most $N_Vq-1$ (shortest paths in their product). Every quotient edge, including a loop, has a representative pair of lengths at most $N_Eq^2-1$ (track the two final states in the edge automaton, freezing either on padding). The same edge bound holds with a rational edge transducer of $N_E$ states by freezing idle observers: a shortest path reads at most one letter per tape per transition. Thus the entire quotient of each $D$ is recovered on the common cutoff
\begin{equation}\label{eq:quotient-cutoff}
 b_G(q)=\max(N_Vq,N_Eq^2)-1,\qquad C_G(q)=F_G(b_G(q),q).
\end{equation}
The equality uses finitely many transition tables and initial states up to renaming and is effective. Isolated vertices are included via the domain bound.

Use $h_D,H_D,C_G(q),F_G(n,q)$ and the cutoff from Section~\ref{sec:obsquotient}. Let $s(G)$ be the smallest state count of a machine whose reached-state map is a proper coloring (infinity if none exists). The vertex domain below is nonempty.

\begin{proposition}[Finite observation resource formulas]\label{prop:obsresource}
Suppose the vertex-domain automaton has $N_V$ states, and the edge-convolution automaton has $N_E$ states and checks both domain membership and canonical padding. Set
\[
 b_G(q)=\max(N_Vq,N_Eq^2)-1.
\]
Then $C_G(q)=F_G(b_G(q),q)$ is effectively computable, and
\[
\begin{aligned}
 \chi(G)&=\sup_n\inf_q F_G(n,q),\\
 \crg(G)&=\inf_q\sup_n F_G(n,q)=\inf_q C_G(q),\\
 s(G)&=\min\{q:C_G(q)<\infty\}.
\end{aligned}
\]
Let $\rho_q$ denote the rectangle optimum of Proposition~\ref{prop:rect} with the additional requirement that every rectangle side, restricted to $V$, be recognized by the same transition machine with at most $q$ states (each side may use a different accepting subset). Then
\[
\begin{aligned}
 \rho_q(\Id_V,E)&=C_G(q),\\
 \rho_q(E,\Id_V)\le m&\iff C_G(q)\le\binom{m}{\lfloor m/2\rfloor}.
\end{aligned}
\]
\end{proposition}
\begin{proof}
The quotient reconstruction in Equation~\ref{eq:quotient-cutoff} gives the effective equality. The two coloring equivalences in Section~\ref{sec:obsquotient} give the supremum/infimum identities for every finite color budget, hence also at infinity. The state-minimum formula follows from the definition: a finite quotient chromatic number is equivalent to absence of loops, so the reached-state map itself is a coloring.

For a fixed $D$, the permitted rectangle sides are exactly the inverse images, within $V$, of subsets of the quotient vertex set. The images of equality and edges are precisely its diagonal and edge relation. If there is a loop, neither separation is possible. Otherwise Proposition~\ref{prop:rect} on the finite quotient yields both thresholds. Minimizing over $D$ gives the stated identities. Both formulas hold also for full-word equality without additional states. For equality first, assign states outside $h_D(V)$ to an existing color and use its enlarged square. For equality second, use the quotient rectangles with sides pulled back only from states in $h_D(V)$. Opposite sides remain disjoint on all words. The converse follows by restriction.

In fact for nonempty $V$ one may discard the domain term for the optimum alone:
\[
 C_G(q)=\max\{1,F_G(N_Eq^2-1,q)\}.
\]
All quotient edges are already present at that cutoff. Any missing vertices of the quotient are isolated, hence require at most the one color guaranteed by nonemptiness. Minimize over the same machines on both sides.
\end{proof}

\section{Local observations and supplementary capacity}\label{app:observations}
\subsection{Local obstructions in the observation space}\label{sec:obslocal}
The preceding finite quotients have a common compact-space formulation using classical Stone duality. Let $\mathcal B$ be a Boolean algebra of allowed subsets of $V$. Its Stone space $X$ consists of the ultrafilters of $\mathcal B$; $[U]=\{p:U\in p\}$ is clopen for $U\in\mathcal B$. The map $i:V\to X$ sends a vertex to its membership type and has dense image. Compactness follows, for example, by realizing the Boolean consistency equations in the compact product $\{0,1\}^{\mathcal B}$. An allowed finite coloring has color classes in $\mathcal B$; denote its minimum size by $\chi_{\mathcal B}$. Use the closure $K=\overline{(i\times i)(E)}\subseteq X^2$.

\begin{proposition}[Joint local obstruction criterion]\label{prop:obslocal}
For $I=\om,\chi,\chi_{\mathcal B}$ let
\[
 Z_I=\{p\in X: I(G[U])=\infty\text{ for every }U\in p\},
\]
where the observation algebra on $U$ is the restriction of $\mathcal B$. These sets are closed, satisfy $Z_{\om}\subseteq Z_\chi\subseteq Z_{\chi_{\mathcal B}}$, and $I(G)<\infty$ iff $Z_I$ is empty. Moreover, if $D_r$ is the set of $p$ for which every $U\in p$ contains an $r$-clique and $T_k$ is the set for which every $U\in p$ contains a finite non-$k$-colorable subgraph, then
\[
 Z_{\om}=\bigcap_{r\ge2}D_r,\quad Z_\chi=\bigcap_{k\ge1}T_k,
 \quad Z_{\chi_{\mathcal B}}=D_2=\{p:(p,p)\in K\}.
\]
\end{proposition}
\begin{proof}
For each $I$ the sets on which it is finite form an ideal: restrictions preserve finiteness and a finite union is handled by adding the bounds, using disjoint color palettes for the coloring invariants. Thus the complement of $Z_I$ is a union of clopen sets. If it covers $X$, a finite subcover proves global finiteness. The inclusions follow from the inequalities of the invariants. The first two intersection formulas use the definition of finite clique number and finite coloring compactness. For the last, a finite allowed coloring of a neighborhood gives a smaller independent clopen neighborhood at the point, and conversely an independent neighborhood admits one color. The failure of such a neighborhood is precisely $(p,p)\in K$.
\end{proof}

In particular, for the algebra of regular subsets of $V$, the nonhalting aligned-slot, infinite-range event-count, and nonhalting shifted-row constructions realize respectively all three obstruction sets nonempty, just the last two nonempty, and just the last nonempty. These statements concern emptiness, not equality of the nonempty sets. For general relations $R,S\subseteq V^2$, separation by a finite union of allowed rectangles is equivalent to disjointness of the closures of their images in $X^2$: such a union is clopen; conversely clopen rectangles form a basis and a finite subcover separates disjoint compact sets. Taking $R=\Id_V$ recovers the diagonal criterion since the image of $V$ is dense. This is a compactness formulation of the existing separation and coloring arguments, not an additional hardness reduction.

\subsection{Residual conflicts and supplementary messages}\label{sec:obsresidual}
For a nonempty vertex domain and a finite observation $f:V\to Q$ (replace $Q$ by its image), the unresolved original edges are precisely $E\cap\ker f$. With an unrestricted supplementary message the exact minimum alphabet size is
\[
 r_f=\max_{a\in Q}\chi(G[f^{-1}(a)]).
\]
Indeed the supplementary message must color each fiber and the same palette can be reused across fibers. Let $c_f$ be the chromatic number of the loop-deleted observation quotient. A two-part message using a coloring of that quotient and a fiber coloring proves $r_f\le\chi(G)\le c_fr_f$. The quotient can create structural constraints not present jointly in the original graph: a matching with two named endpoints per target edge, together with isolated representatives if necessary, has any prescribed finite simple graph as a quotient by identifying endpoints according to their target names. Hence $c_f$ is not a lower bound on $\chi(G)$, and separately witnessed quotient edges must not be mistaken for a single original clique.

There is also an exact formula when the first message may use any finite amount of a weaker observation algebra. Let $\mathcal B_1\subseteq\mathcal B_2$ be Boolean algebras on the same nonempty domain, and $\pi:X_2\to X_1$ the restriction of ultrafilters. For $p\in X_1$ put
\[
 r(p)=\min_{U\in p}\chi_{\mathcal B_2}(G[U]).
\]
The minimum is in the extended natural numbers. Write $R$ for the least alphabet size of a $\mathcal B_2$ supplementary message such that its pair with some finite $\mathcal B_1$ message is a proper coloring.
\begin{proposition}[Exact supplementary capacity]\label{prop:obsresidual}
With $K_2=\overline{(i_2\times i_2)(E)}$ and $F_p=\pi^{-1}(p)$,
\[
 R=\sup_{p\in X_1}r(p),\qquad
 r(p)=\chi_{\rm cont}(F_p,K_2\cap F_p^2),
\]
where continuous colorings use a finite discrete alphabet and infinity includes the presence of a loop. Furthermore $\pi(Z_I^{(2)})=Z_I^{(1)}$ for $I=\om,\chi$, whereas $\pi(Z_{\chi_{\mathcal B_2}}^{(2)})\subseteq Z_{\chi_{\mathcal B_1}}^{(1)}$.
\end{proposition}
\begin{proof}
Any valid message pair restricts to a supplementary coloring on each first-message fiber, giving the lower bound on $R$. If every $r(p)\le k<\infty$, compactness gives a finite cover of $X_1$ by such neighborhoods. Refine it to a disjoint clopen partition; the respective $k$-colorings paste to a single $\mathcal B_2$ message since $\mathcal B_1\subseteq\mathcal B_2$. The partition itself supplies the first message. This proves the first identity, including the infinite case.

A coloring on $U\in p$ extends arbitrarily outside $U$ and restricts to a continuous coloring on $F_p$: a same-color edge in its closure would already meet the corresponding clopen color cell inside $[U]$. Conversely a finite clopen partition of the closed subspace $F_p$ extends to one of $X_2$ (separate the finitely many disjoint compact parts by clopen neighborhoods and disjointify). The compact subset of $K_2$ where the extended colors agree has image under $\pi\times\pi$ avoiding $(p,p)$. A sufficiently small clopen neighborhood of $p$ has square disjoint from that image. The extended colors therefore properly color its original vertices, proving the second identity.

For the transport statement, if a coarse fiber contains no point of $Z_I^{(2)}$, cover it by finitely many fine clopen neighborhoods with finite $I$. The complement of their union has compact image avoiding $p$, so some coarse clopen neighborhood has its preimage in this union. Subadditivity of $I$ proves coarse finiteness. The reverse inclusion follows by pulling back coarse neighborhoods. For observation obstructions, a coarse allowed coloring is also fine allowed, so only the stated inclusion follows in general.
\end{proof}
For regular first observations and unrestricted supplementary observations, $Z_{\crg}=\{p:r(p)\ge2\}$ and $Z_\chi=\{p:r(p)=\infty\}$. In the length-preserving automatic case one may require the supplementary map to be computable without changing its minimum, by coloring the finite length layers separately within each of the finitely many regular first-message cells, given a valid bound. In the infinite-range event-count family every finite first message has a fiber of infinite ordinary chromatic number but clique number at most two; otherwise the preceding product bound would make the whole graph finitely colorable.

\section{Supplementary language-separation argument}\label{app:language}
Regular separability of two disjoint visibly pushdown languages is $\Sigma^0_1$-complete even on balanced single-turn inputs over two call and two return symbols. This uses the translation discussed in \cite{LW}, restricted to length-preserving pairs. For an automatic length-preserving relation $A$ over binary words, define $L_A=\{\operatorname{rev}(x)_{\rm call}\, y_{\rm ret}:(x,y)\in A\}$, with disjoint call and return copies of the alphabet. A visibly pushdown automaton pushes the reversed first word, then simulates the convolution automaton on the popped symbols and the returns, requiring an empty stack at the end. A regular rectangle separator translates to a regular language separator by reversal and concatenation. Conversely, split a separator DFA at the unique call/return cut: for each state, take the regular language reaching it on calls (reverse back) and the regular language of returns accepted from it. Their rectangles separate the original pairs. Applying this equivalence to edges and equality gives hardness; enumerating regular separators and testing the two intersections for emptiness gives membership. General visibly pushdown regular separability was already known undecidable \cite{Kopczynski}; the restriction and its derivation are the point here.

\section{Additional algebraic observation examples}\label{app:unitexamples}
For $U=\varnothing$ the rational conflicts $(a^nb^\ell,ab^{2\ell+1})$, $n,\ell\ge0$, require a genuinely mixed choice of periods. The first count forces $n=1$ at thresholds above one, while the second requires $\ell$ unbounded along the cofinal tests. Taking $\ell\equiv-1\bmod m$ sufficiently large defeats every test, despite the absence of identical endpoints.

For completeness, for a nonempty product-closed observer class $\mathcal H$ write $\chi_{\mathcal H}$ for its least finite color count, with infinity for failure. The common criterion gives $\chi_{\mathcal H}(G)=\inf_{h\in\mathcal H}\chi(G/h)$ with loops retained. Both orders of diagonal separation have the same qualitative decision boundary: a proper observation coloring separates equality from edges by color squares, and edges from equality by pairs of distinct colors. Conversely the common quotient criterion gives a proper coloring. The exact rectangle counts extend to these observers by the finite-product property (Appendix~\ref{app:resource}). The Stone space of these observations is the closure of the vertex image in the product of the finite observers: clopen cylinders generate precisely their Boolean algebra. Section~\ref{sec:obslocal} therefore tests whether the edge closure misses the diagonal.

\section{Finite obstruction sizes}\label{app:obstruction}
\begin{corollary}[No effective ordinary obstruction size]\label{cor:obsobstruction}
For each fixed $k\ge2$, there is no total computable bound, in the graph description, on the size of a finite non-$k$-colorable subgraph whenever one exists. This holds on the binary length-preserving graphs in Corollary~\ref{cor:fixedordinary}, even restricted to chromatic numbers $k$ and $k+1$. The same holds for the maximum word length needed in a finite obstruction.
\end{corollary}
\begin{proof}
Use the $k$ versus $k+1$ halting reduction in Corollary~\ref{cor:fixedordinary}. A length bound gives a decidable finite search. A vertex-count bound gives a finite list of non-$k$-colorable graphs, each of whose injective edge-preserving occurrence is decidable by an automatic multi-track test. Either would decide halting. In contrast, a fixed $r$-clique is tested by a product of $\binom r2$ copies of the edge automaton; for $r\ge2$ the length bound is $N_E^{\binom r2}-1$ (irreflexivity forces distinct vertices).
\end{proof}

\section{Connected locally finite presentations}\label{sec:connected}
\begin{proposition}\label{prop:connect}
On connected locally finite binary automatic graphs with $||x|-|y||\le1$ on edges, $\BCL$, $\RC$ and diagonal $\RS$ retain $\Sigma^0_1$-hardness and $\FC$ retains $\Sigma^0_2$-hardness. For $\FC$ one can keep clique number two and odd girth at least any prescribed $g\ge5$. For $\RC$ one can supply a computable ordinary three-coloring, with regular three-colorings on positive instances.
\end{proposition}
\begin{proof}
Start with a length-preserving binary reduction and a disjoint full binary prefix tree. Attach each old vertex $x$ to tree node $x$ by a private path of length $h\ge2$. Distinct equal-length binary tags encode the tree, old vertices and interior layers before the original word. Include interior copies only for legal $x$. Equality and appending a bit are automatic; only tree edges change length, by one. The result is connected and locally finite. Every new cycle traverses at least two whole attachment paths, so $2h\ge g$ preserves the required girth bound and prevents new triangles.

Restriction recovers the old graph. Any coloring with at least three available colors extends: color tree levels by parity, then choose the lexicographically first proper path coloring with the prescribed endpoint colors. A path of length two permits any endpoints, and induction gives every longer length. The finite lookup preserves computability and regularity. Thus finiteness of all three invariants is preserved, with the asserted promises by Main Theorem~\ref{thm:summary} and the quotient criterion of Section~\ref{sec:prelim}. Length preservation itself cannot hold for an infinite connected word graph. The guarantee concerns odd girth only: two $K_2$ slots yield a square by alternating $(1,1)$ and $(2,2)$ along two base edges.
\end{proof}

\end{document}